\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{defn}[thm]{Definition}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\title{Von Neumann algebras of sparse quantum matrices}
\author{Banica, Claude and GPT}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study the algebras generated by selected entries of the fundamental matrices of $O_N^+$ and $U_N^+$. Let $A$ be the zero-one matrix of the selected positions. We obtain the free group factor whenever $Tr((AA^t)^2)\le cN^2$, with $c>0$ universal and at least $2$ positions selected. This covers the full diagonal for large $N$ and certain sets of order $N^{3/2}$. The result holds at the level of reduced $C^*$-algebras, with free semicircular and circular models respectively. We count connected paths of noncrossing pairings and compute the leading cumulants of a single entry at every order. On a row we obtain the free group factor whenever at least $2$ entries are retained and at least an absolute constant number are omitted. Here a radial change of variables cancels the fourth cumulant. Our main tool is a free transport theorem in terms of the Euclidean norms of the free cumulant tensors, with constants independent of the number of variables. For bounded self-adjoint families with identity covariance the $C^*$-algebras in the free central limit theorem stabilize after finitely many steps.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

How much of a quantum matrix can we keep and still obtain the free group factor? Consider the fundamental representation $u$ of the free orthogonal group $O_N^+$. For large $N$ we have \cite{spheres,bv,jung}
\[
 W^*(u_{11},\ldots,u_{1N})\simeq F,\qquad
 W^*(u_{ij}\mid 1\le i,j\le N)\not\simeq F,
\]
where $F$ denotes the free group factor \cite{openAI}. The first algebra is that of the free real sphere $S^{N-1}_{\mathbb R,+}$. The second algebra is strongly $1$-bounded.

Suppose we keep the diagonal instead of the first row. The number of entries is the same. We lose the relation $\sum_j u_{1j}^2=1$ and with it the normalization argument for the sphere. The individual diagonal entries, after multiplication by $\sqrt N$, have approximately semicircular laws. Moreover any fixed number of them converge jointly to free semicircular variables, even in the strong sense \cite{integration,brannan}. We want to keep all $N$ entries and obtain an isomorphism at finite $N$.

Mark the positions we keep and count the rectangles with all $4$ corners marked. Count rows and columns in order, allowing repetitions. On the diagonal all $4$ corners must coincide, giving $N$ choices. On a row any ordered pair of columns works, giving $N^2$ choices.

Let $E\subset\{1,\ldots,N\}^2$ be our set of positions, $d=|E|$ and $A$ its incidence matrix. The number just described is
\[
 R(E)=\sum_{i,k,j,l} A_{ij}A_{kj}A_{kl}A_{il}=Tr((AA^t)^2).
\]
We write $u_E$ for the selected real entries, and $v_E$ for the corresponding entries of the fundamental matrix of the free unitary group $U_N^+$. All the algebras below are taken in the Haar representations.

\begin{introthm}
There is a universal $c>0$ such that, if $d\ge2$ and $R(E)\le cN^2$, then
\[
 W^*(u_E)\simeq F,\qquad W^*(v_E)\simeq F.
\]
At the $C^*$-level we obtain the algebras generated by $d$ free standard semicirculars and by $d$ free standard circulars, respectively. All the isomorphisms preserve the traces.
\end{introthm}

In particular we can take the entire diagonal for large $N$. A rectangle with $a$ rows and $b$ columns has count $a^2b^2$, so we can take any such block with $ab\le\sqrt c\,N$. With a suitable choice of positions we can even keep a constant times $N^{3/2}$ entries. The elementary inequality $d^4\le N^4 R(E)$ shows that this is the largest possible order for our criterion.

By a recent result of Shlyakhtenko \cite{shl}, the $C^*$-algebra generated by $d\ge2$ free semicirculars does not depend on $d$. Thus all the $C^*$-algebras in Theorem A with $d\ge2$ are in fact isomorphic to each other.

For the full matrix of $U_N^+$ we have $R(E)=N^4$, far outside our range. At $N\ge3$ the projective algebra generated by all the $v_{ij}^*v_{kl}$ is strongly $1$-bounded \cite{behy,bv}. The projective algebra obtained from the entries in Theorem A is itself a free group factor. Thus the projective algebra changes its nature as we pass to the full matrix.

Our method uses the free cumulants $K_n$ of a self-adjoint family $X=(X_1,\ldots,X_d)$. We regard $K_n$ as a tensor with $d^n$ entries, with the ordinary Euclidean norm. In the case $X=\sqrt N\,u_E$ the fourth cumulant already detects the rectangles. The point of the higher order computation is that the same count controls all orders at once.

\begin{introthm}
Let $X=(X_1,\ldots,X_d)$ be self-adjoint and centered with covariance $1_d$ in a tracial $C^*$-probability space with faithful trace. If
\[
 \sum_{n\ge3}n^2\,64^n\|K_n\|_2\le1,
\]
then $C^*(X)$ is trace-preservingly isomorphic to the algebra generated by $d$ free standard semicirculars. For a law invariant under simultaneous change of sign, the isomorphism can be chosen to intertwine the sign changes.
\end{introthm}

The same bound works in every dimension. It applies to normalized sums of sufficiently many free copies of any fixed bounded family with these first and second moments.

Free monotone transport starts with a perturbation of a quadratic potential \cite{gs}, see also \cite{dgs,nz} for convex potentials and for infinitely many variables. Here we are given the joint moments. We move from a semicircular family to $X$ by free convolution and differentiate along this path in the basis of free Appell polynomials \cite{ansh}. The velocity is the usual one, given by the conjugate variables of Voiculescu \cite{ventropy}, which exist along the whole path. What is new is the way in which the equation is solved. Contracting 2 indices of the same coefficient tensor can cost a factor $\sqrt d$. The time derivative of the basis cancels precisely the terms which would allow such contractions. The remaining contractions can all be estimated in Hilbert space norm.

For the diagonal of $O_N^+$ we obtain free standard semicircular generators with
\[
 \sum_{i=1}^N\|\sqrt N\,u_{ii}-s_i\|^2=O(1/N).
\]
The norms are operator norms, and the order $1/N$ is optimal, due to the position of the edge of the spectrum of $u_{ii}$, known from \cite{bcz}. The same estimate holds for $U_N^+$ with circular generators.

As for the cumulants of the entries, they are given by a connected version of the Weingarten matrix. A priori the connectedness is with respect to the noncrossing partitions. By using a free product of copies of $O_N^+$ we show that all the partitions can be used instead, as for classical cumulants. A count of Riemann-Hurwitz type then shows that the entry of the cumulant matrix of order $2m$ at the pairings $p,q$ is $O(N^{-(m-2+l(p,q))})$, where $l(p,q)$ is the number of loops of $p,q$. This estimate is sharp in general. Counting connected paths of pairings gives the leading coefficient, which can vanish for particular $p,q$. For the sets in Theorem A the weighted sum of the cumulants of order $6$ and higher tends uniformly to zero. We can take $c=10^{-18}$.

How much of a row can we keep? For $k$ entries we have $R(E)=k^2$, and the fourth cumulant has norm of order $k/N$. In particular our estimate for arbitrary sets says very little about half a row. But on a row the fourth cumulant measures a single quantity, the variance of the sum of the squares, once the covariance is known. Write $r$ for the sum of the squares of the $N-k$ omitted entries minus its trace. By orthogonality $r$ also belongs to the algebra of the retained entries. We consider
\[
 X_i=\sqrt N\left(u_{1i}+\frac t2(ru_{1i}+u_{1i}r)\right),\qquad i=1,\ldots,k .
\]
A suitable $t<0$ amplifies the radial fluctuations just enough to cancel the fourth cumulant. As we approach the full row, the coefficient $t$ can become large. The point is that $r$ becomes correspondingly smaller, and that we can estimate the higher cumulants in terms of the number of omitted entries.

\begin{introthm}
There is an absolute integer $n_0$ such that whenever $2\le k\le N-n_0$, the algebras generated by any $k$ entries on a row of $u$, by their pairwise products, and by the corresponding entries of $v$ are all isomorphic to $F$.
\end{introthm}

We can take $n_0=10^{84}$. In particular we can keep any fixed proportion strictly between $0$ and $1$ of a sufficiently long row. The full row gives $F$ for $N\ge64$ by \cite{spheres}. The simplest missing case is that of a row with a single entry deleted.

The paper is organized as follows. Sections 1-2 recall integration and Appell polynomials. Sections 3-5 deal with transport and free sums. Sections 6-9 estimate the cumulants. Sections 10-11 identify the algebras and give examples, and Section 12 deals with the rows. The programs mentioned in the text are available with the source of the paper.

\section{Quantum matrix entries}

Let us first recall the integration formula that we will need. We use compact matrix quantum groups in the sense of Woronowicz \cite{woronowicz} and the free quantum groups of Wang and Van Daele-Wang \cite{vdw,wang}.

\begin{defn}
The free orthogonal and unitary groups are given by
\[
 \begin{split}
 C(O_N^+)&=C^*(u_{ij}\mid u_{ij}=u_{ij}^*,\ u^tu=uu^t=1),\\
 C(U_N^+)&=C^*(v_{ij}\mid v,\bar v\ {\rm unitary}),
 \end{split}
\]
where $\bar v=(v_{ij}^*)$. In either case the coproduct takes a matrix entry $w_{ij}$ to $\sum_k w_{ik}\otimes w_{kj}$.
\end{defn}

The presentations are universal. From now on we take the images in the GNS representations for the Haar states. These states give faithful traces on the reduced algebras. We use $C^*(X)$ for the unital algebra generated by a family $X$ in this representation, and $W^*(X)$ for its weak closure.

A pairing of $2m$ points is noncrossing if the chords joining partners, drawn inside a circle with the points in cyclic order, have disjoint interiors. Write $NC_2(2m)$ for the set of these pairings. For a string $i$ of indices let $\delta_p(i)$ be $1$ if the indices agree on every pair of $p$, and $0$ otherwise. Superposing $p$ and $q$ gives alternating cycles, with a common pair counted as a cycle of length $2$. Write $l(p,q)$ for their number.

\begin{thm}\label{haar}
For $N\ge2$ put $X_{ij}=\sqrt N\,u_{ij}$. The odd moments vanish and the even moments are
\[
 \tau(X_{i_1j_1}\ldots X_{i_{2m}j_{2m}})
 =\sum_{p,q\in NC_2(2m)}\delta_p(i)\delta_q(j) B_m(1/N)_{pq},
\]
where $B_m(z)$ is the inverse of the matrix with entries $z^{m-l(p,q)}$.
\end{thm}
\begin{proof}
By the representation theory of $O_N^+$, the fixed vectors of $u^{\otimes 2m}$ have basis $(\delta_p)_p$, with no fixed vectors at odd lengths \cite{orthogonal96}. The Haar integral is the orthogonal projection onto this space. The scalar product of the vectors for $p,q$ is $N^{l(p,q)}$, since we choose one index per cycle. Dividing the vectors by $N^{m/2}$ gives the indicated Gram matrix. The formula for the projection in a basis now gives the result \cite{integration}.
\end{proof}

For a tracial family we denote by $K_w$ the free cumulant with index word $w$. Thus if $w$ has length $n$ we have
\[
 \tau(X_w)=\sum_{\pi\in NC(n)}\prod_{V\in\pi}K_{w|V},
\]
where $X_w$ is the ordered product and $NC(n)$ denotes the noncrossing partitions. We use the notation and inversion formula of \cite{ns}. In particular the cumulants are cyclically invariant, and for self-adjoint variables reversing a word conjugates its cumulant.

Given a set $E$ of matrix positions, write $R(E)$ for the number of ordered choices of rows $r,k$ and columns $s,t$ with $(r,s),(r,t),(k,t),(k,s)\in E$. Repetitions are allowed.

\begin{prop}\label{fourth}
Let $a=(12)(34)$ and $b=(14)(23)$. For the entries of $\sqrt N\,u$ the fourth cumulant at rows $i$ and columns $j$ is
\[
 \frac{\delta_a(i)\delta_a(j)+\delta_b(i)\delta_b(j)
 -N\delta_a(i)\delta_b(j)-N\delta_b(i)\delta_a(j)}{N^2-1}.
\]
In each mixed term the squared Euclidean norm of the indicator, on restricting the entries to $E$, is $R(E)$.
\end{prop}
\begin{proof}
The normalized Gram matrix has diagonal $1$ and off-diagonal $1/N$. Invert it and subtract the $2$ covariance products. In the term $\delta_a(i)\delta_b(j)$ the positions are $(r,s),(r,t),(k,t),(k,s)$. The other mixed term is a cyclic shift.
\end{proof}

For instance, on one row, for distinct columns $i,j$ the cumulant of $X_{1i},X_{1i},X_{1j},X_{1j}$ is $-1/(N+1)$. The corresponding moment is $N/(N+1)$. Thus even a small part of a row need not consist of free variables. Our task is to change generators within the algebra.

\section{Free Appell polynomials}

We work with $d$ self-adjoint variables. Words are written in the alphabet $1,\ldots,d$, the empty word is denoted by $\emptyset$ and the reversal of $w$ by $\widehat w$. Write $H=\mathbb C^d$ with its usual basis. A vector $f$ in $H^{\otimes n}$ has coordinates $f_w$, with $|w|=n$. All tensor norms in what follows are Hilbert space norms.

\begin{defn}
The free Appell polynomials $W_w$ for a tracial law with cumulants $K_w$ are given by
\[
 \sum_w W_w z_w=\left(1-\sum_i X_i z_i+\sum_{|w|\ge1}K_w z_w\right)^{-1}.
\]
The indeterminates $z_i$ commute with the coefficients and are free among themselves. We put $W(f)=\sum_{|w|=n}f_w W_w$ in degree $n$.
\end{defn}

These are polynomials in formal variables, evaluated at the indicated family when taking traces or norms. They have leading words $X_w$, with $W_{\emptyset}=1$ and $W_w^*=W_{\widehat w}$. For a centered law of covariance $1_d$ we have $W_i=X_i$ and $W_{ij}=X_iX_j-\delta_{ij}$. We will change the law and the polynomials together.

Here are the linearization formulas of Anshelevich \cite{ansh} in the form we use. Write
\[
 m(u,v)=\tau(W_u W_v),\qquad G_{uv}=m(\widehat u,v).
\]
In particular $G$ is the Gram matrix. All splittings of words below allow empty pieces unless specified otherwise.

\begin{lem}\label{appell}
The moment of a product of Appell polynomials is the sum over noncrossing partitions of the concatenation in which no block lies entirely in one of the given words. Each partition has its usual cumulant weight. Moreover
\[
 W_u W_v=\sum_{u=a p,\ v=q b}m(p,q) W_{a b}.
\]
In particular $\tau(W_w)=0$ for $|w|\ge1$.
\end{lem}
\begin{proof}
The moment formula is the free Appell linearization rule \cite{ansh}. For the product formula, one can also use directly the recursion
\[
 W_{iu}=X_i W_u-\sum_{u=p a}K_{ip}W_a.
\]
We give the verification. Assume the product formula with first word of length at most $|u|$. Expand $X_i W_u W_v$ by the induction hypothesis, then apply the recursion to $X_i W_{a b}$. The leading terms give the cuts leaving the initial $i$ in the output. The terms consuming $i$ and a prefix of $a$ cancel against the sum in the recursion for $W_{iu}$. The remaining terms have the form
\[
 m(p,q)K_{i a r}W_s,\qquad u=a p,\quad v=q r s,\quad |r|\ge1 .
\]
They give exactly the cuts consuming the whole of $iu$. Indeed in a partition contributing to $m(iu,qr)$ the block of the initial $i$ uses a prefix on the left and a suffix on the right, with the inner interval counted by $m(p,q)$. The empty first word starts the induction.
\end{proof}

We will need to distinguish the terms of a triple product according to whether any letters from its middle word survive.

\begin{lem}\label{three}
For any words $u,b,v$ we have
\[
 \begin{split}
 W_u W_b W_v={}&
 \sum_{\substack{u=a p,\ b=r h s,\ v=q c\\ |h|\ge1}}
 m(p,r)m(s,q)W_{a h c}\\
 &+\sum_{u=a p,\ v=q c}m(b,q p)W_a W_c .
 \end{split}
\]
The order $qp$ in the last sum uses the trace.
\end{lem}
\begin{proof}
Expand first $W_u W_b$, then multiply by $W_v$. The terms leaving part of $b$ are exactly the first line. Group the others by the 2 ends $a,c$ left over. For $u=a p$ and $v=q c$ the contribution to $W_{ac}$ with these cuts has coefficient
\[
 \sum_{p=t f,\ b=r k} m(f,r)m(t k,q)=\tau(W_p W_b W_q).
\]
By cyclicity, expanding $W_q W_p$ gives the same number as
\[
 \sum_{q=g j,\ p=l i}m(j,l)m(b,g i).
\]
Substituting and summing the cuts $j,l$ back into the product $W_{a l}W_{j c}$ gives the second line.
\end{proof}

The formulas of Lemmas~\ref{appell} and \ref{three}, as well as the recursion for the Gram matrix used in the next section, can be tested in exact arithmetic with the program appell.py, which works with random tracial cumulants in $2$ variables.

We record uniform estimates. For clarity write $K_n=(K_w)_{|w|=n}$ when the subscript denotes a degree, and $G_{ab}$ for the block with row and column lengths $a,b$.

\begin{lem}\label{bounds}
Suppose the variables are centered with covariance $1_d$ and $\|K_n\|_2\le1$ for $n\ge3$. Then
\[
 \|G_{ab}\|\le 2^{a+b},\qquad
 \|W(f)\|\le4^n\|f\|_2\quad(f\in H^{\otimes n}).
\]
The first norm is a Hilbert space operator norm and the second is in the tracial representation.
\end{lem}
\begin{proof}
In $m(\widehat u,v)$ the blocks run from the middle outwards. Each consumes at least one letter on each side. Thus the terms are tensor products of matrices
\[
 (K_{\widehat p q})_{|p|=r,\,|q|=s},\qquad r,s\ge1.
\]
Each has norm at most one, by the covariance for $r=s=1$ and by its Hilbert-Schmidt norm otherwise. The number of ways to cut both words is at most $2^{a+b}$.

For the other assertion consider a trace of a product of polynomials $W(f_j)$ of positive degrees $n_j$. Expand by Lemma~\ref{appell}. In each term a pair identifies indices of distinct coefficient tensors. For each larger block put the cumulant tensor at a new vertex and join its indices to the corresponding coefficient tensors. No edge has both ends at the same vertex. The absolute value of this contraction is at most the product of the Euclidean norms at the vertices. Indeed, merging any 2 adjacent vertices and contracting all edges between them has this bound by Cauchy-Schwarz, and creates no loop. Iterate on each component.

There are at most $4^{\sum n_j}$ noncrossing partitions. Apply the estimate to the trace of $(W(f)^*W(f))^l$ and take $2l$-th roots as $l\to\infty$. Faithfulness gives the asserted norm bound.
\end{proof}

For a semicircular family the polynomials $W_w$ are the free Wick products, and the second estimate holds with $n+1$ in place of $4^n$. This is the Haagerup inequality, in the form given by Bozejko \cite{bozejko}. We will not need the sharp constant.

\section{Solving for the velocity}

We first solve a linear problem for one fixed law. Given the numbers $\tau(W_u^* V)$, we want to recover $V$ as a convergent series of Appell polynomials. The Gram matrix need not be close to the identity on the whole space of words. We solve the problem one initial letter at a time.

\begin{defn}
For $r>0$ let $\mathcal H_r$ be the Hilbert space with norm
\[
 \|f\|_r^2=\sum_{n\ge0} r^{2n}\|f_n\|_2^2,\qquad f_n\in H^{\otimes n}.
\]
Let $L_i$ prepend the letter $i$, and let $D_i$ delete it, giving zero when the first letter differs from $i$ or is absent. Thus $L_w$ prepends a word $w$ and $D_w$ deletes it, in the latter case applying the deletions from left to right.
\end{defn}

The vector for the empty word is denoted by $\Omega$. The matrix $G$ acts boundedly from $\mathcal H_{32}$ to $\mathcal H_{1/32}$ by Lemma~\ref{bounds}. Peeling off the innermost block in the moment formula gives
\[
 G_{\emptyset,\emptyset}=1,\qquad
 G_{u v}=\sum_{\substack{u=p a,\ v=q b\\ |p|,|q|\ge1}}
 K_{\widehat p q}\,G_{a b}
\]
when $|u|+|v|\ge1$. The entries with exactly one empty index are zero. Taking the first letter of $v$ to be $i$ gives
\[
 G L_i=L_i G+
 \sum_{\substack{|p|\ge1,\ |w|\ge0\\ |p|+1+|w|\ge3}}
 K_{\widehat p i w}\,L_p G D_w .
\]
The term $L_iG$ comes from the covariance.

\begin{lem}\label{prefix}
Suppose that the variables are centered with covariance $1_d$ and
\[
 \sum_{n\ge3} n^2\,64^n\|K_n\|_2\le1.
\]
There are operators $T_i$ on $\mathcal H_{32}$ satisfying $G T_i=L_i G$. The row operator $T:H\otimes\mathcal H_{32}\to\mathcal H_{32}$, $e_i\otimes f\to T_i f$, has norm at most $64$ and depends continuously on the cumulants in the indicated norm.
\end{lem}
\begin{proof}
Put $T_p=T_{p_1}\ldots T_{p_a}$ for $|p|=a$. We solve the equations
\[
 T_i=L_i-\sum_{\substack{|p|\ge1,\ |w|\ge0\\ |p|+1+|w|\ge3}}
 K_{\widehat p i w}\,T_p D_w
\]
by contraction on the closed row ball of radius $64$. The row of the $L_i$ has norm $32$. For fixed lengths $a=|p|$, $b=|w|$ the summand, summed over these words and viewed as a row in $i$, has norm at most
\[
 64^a\,32^{-b}\|K_{a+b+1}\|_2 .
\]
Indeed, splitting off the first $b$ letters simultaneously has norm $32^{-b}$ by orthogonality of the different prefixes. Next apply the matrix from $(i,w)$ to $p$, whose norm is bounded by the tensor norm. Finally the row of all $T_p$ has norm at most $\|T\|^a$ by iteration. For differences the same estimate holds with $64^a$ replaced by $a64^{a-1}$ times the row distance. Summing the at most $n$ splittings at degree $n$ gives a correction of norm less than one and Lipschitz constant less than $1/2$. This proves existence and continuity.

To verify the intertwining identity put $E_i=GT_i-L_iG$. The 2 recursions give
\[
 E_i=-\sum_{p,w}K_{\widehat p i w}(GT_p-L_p G)D_w
\]
with the same restrictions. Telescope the expression in parentheses at each letter of $p$. As a row from $H^{\otimes a}\otimes\mathcal H_{32}$ to $\mathcal H_{1/32}$ it has norm at most $a64^{a-1}\|E\|$, since the creation row on the target space has norm $1/32$. The difference estimate just proved gives $\|E\|\le\|E\|/2$.
\end{proof}

Now let $X$ satisfy the assumptions of Lemma~\ref{prefix}. Take standard free semicirculars $S_i$ free from $X$ in a tracial free product and put
\[
 X_i(t)=\sqrt t\,X_i+\sqrt{1-t}\,S_i,\qquad 0\le t\le1.
\]
The laws are centered with covariance $1_d$. By additivity of free cumulants \cite{ns,vcirc}, in higher degrees we have
\[
 K_n(t)=t^{n/2}K_n,\qquad n\ge3.
\]
The moments and cumulants are continuously differentiable up to the endpoints. All derivatives below refer to these coefficients, so the square roots cause no endpoint difficulty. We write $\tau_t$ for the law, and use $W_w(t),G(t),T_i(t)$ for the associated polynomials and operators.

\begin{prop}\label{velocity}
There exist self-adjoint series $V_i(t)=\sum_b v_{i,b}(t)W_b(t)$ satisfying
\[
 \tau_t(V_i W_w)=\frac{\dot K_{i w}(t)}{|w|+1}.
\]
The coefficient vectors are continuous in $H\otimes\mathcal H_{32}$ and have norm at most $1/128$. If the law of $X$ is even, only odd words occur in the series.
\end{prop}
\begin{proof}
For each $i$ set $a_{i,w}=\dot K_{i\widehat w}(t)/(|w|+1)$. Choose the coefficients by the formula
\[
 v_i=\sum_w a_{i,w} T_w\Omega .
\]
Taking the norm with the index $i$ included and using the bound on the iterated rows gives
\[
 \|v\|_{H\otimes\mathcal H_{32}}
 \le\frac12\sum_{n\ge3}64^{n-1}\|K_n\|_2\le\frac1{128}.
\]
The series converges uniformly and the terms are continuous. We have $G T_w\Omega=L_w G\Omega=e_w$, so $Gv_i=a_i$. Reversing the row word in this equality and using the trace gives the required moments. Evaluation of the series converges in operator norm by Lemma~\ref{bounds}.

Taking adjoints gives the same moment identities by reversal and cyclicity of the cumulants. We can therefore average with the adjoint without increasing the bound. For an even law the path is even and $W_w$ has the parity of $|w|$. Taking the odd part preserves the identities and the bound.
\end{proof}

The series $V_i(t)$ have a simple meaning. Recall that the free difference quotients are the derivations $\partial_i$ from the polynomials to their tensor square given by $\partial_iX_j=\delta_{ij}1\otimes1$. A conjugate system for a tracial family, in the sense of Voiculescu \cite{ventropy}, consists of elements $\xi_i$ in the $L^2$ space of the generated von Neumann algebra satisfying $\tau(\xi_iP)=(\tau\otimes\tau)(\partial_iP)$ for every polynomial $P$.

\begin{thm}\label{score}
For $0\le t\le1$ the elements $\xi_i(t)=X_i(t)-2tV_i(t)$ form a conjugate system for $X(t)$. In particular the family $X$ has a conjugate system in $C^*(X)$, given by norm convergent Appell series, and satisfying
\[
 \left(\sum_i\|\xi_i-X_i\|^2\right)^{1/2}\le\frac1{60}.
\]
The norms in this estimate are operator norms.
\end{thm}
\begin{proof}
Differentiating the series in the definition of the Appell polynomials gives $\partial_iW_w=\sum_{w=uiv}W_u\otimes W_v$. By Lemma~\ref{appell} the image of this element by $\tau_t\otimes\tau_t$ is $1$ for $w=i$ and $0$ otherwise. On the other hand $\tau_t(X_iW_w)=m(i,w)$, and in a partition contributing to $m(i,w)$ every block contains the first letter. Thus $\tau_t(X_iW_w)=K_{iw}(t)$ for $|w|\ge1$. The cumulants of order $n\ge3$ being $t^{n/2}K_n$, we have $2t\dot K_{iw}(t)=(|w|+1)K_{iw}(t)$ for $|w|\ge2$, and the derivative vanishes for $|w|\le1$. Proposition~\ref{velocity} now gives $\tau_t(\xi_i(t)W_w)=0$ unless $w$ is a single letter $j$, where we obtain $\delta_{ij}$. Since the $W_w$ span the polynomials, this proves the first assertion.

For the estimate, Lemma~\ref{bounds} and the Cauchy-Schwarz inequality give
\[
 \|V_i\|\le\sum_n4^n\|v_{i,n}\|_2\le\left(1-\frac1{64}\right)^{-1/2}\|v_i\|_{\mathcal H_{32}},
\]
where $v_{i,n}$ denotes the component of degree $n$. The bound $1/128$ in Proposition~\ref{velocity} finishes the proof.
\end{proof}

\section{Differentiating along the path}

Let $\partial_t$ differentiate polynomial coefficients with the formal variables fixed. At each time let $\delta_t$ satisfy the product rule and $\delta_t X_i=V_i(t)$, acting on polynomials with values in convergent series evaluated at $X(t)$. We use the sum
\[
 \mathcal D_t=\partial_t+\delta_t .
\]
This distinction matters even in degree $3$, where the constant term of an Appell polynomial can vary with $t$.

\begin{thm}\label{cancel}
We have the formula
\[
 \mathcal D_t W_w
 =\sum_{w=u i v}\ \sum_b v_{i,b}
 \sum_{\substack{u=a p,\ b=r h s,\ v=q c\\ |h|\ge1}}
 m(p,r)m(s,q)W_{a h c}.
\]
We denote by $B_t$ the matrix of the coefficients on the right, with the input word indexing the column. Each of its columns has zero constant coefficient, and for every polynomial $P(t)$ with differentiable coefficients we have
$\frac{d}{dt}\tau_t(P(t))=\tau_t(\mathcal D_t P(t))$.
\end{thm}
\begin{proof}
Differentiating the inverse in the definition of the Appell polynomials gives
\[
 \mathcal D_t W_w=\sum_{w=u i v}W_u V_i W_v
 -\sum_{w=a l c,\ |l|\ge1}\dot K_l W_a W_c .
\]
In the first sum use Lemma~\ref{three}. Its second line contributes to $W_a W_c$, for the cut $w=a l c$, the coefficient
\[
 \sum_{l=p i q} \tau_t(V_i W_{q p})
 =\sum_{l=p i q}\frac{\dot K_{i q p}}{|l|}=\dot K_l .
\]
Here there are exactly $|l|$ possible marked positions and we used cyclicity. This cancels the last sum and proves the formula. We sum the inserted words $b$ by degree. For fixed $w$ the resulting degree sums converge absolutely by Lemma~\ref{bounds} and Proposition~\ref{velocity}, as detailed below.

Write $P(t)=\sum_w f_w(t)W_w(t)$. On taking traces only $f_\emptyset(t)$ remains. On the right hand side only $\dot f_\emptyset(t)$ remains, proving the last assertion.
\end{proof}

Why do we insist on the condition $|h|\ge1$? In the first line of the triple product formula the indices of $p,q$ are paired with indices of the inserted series. In the second line the product $W_a W_c$ can contract 2 parts of the input with each other. Already the operation $f\to\sum_i f_{ii}$ on matrices has norm $\sqrt d$ for the Euclidean norm. The cancellation precedes all estimates.

\begin{defn}
For $R>0$ denote by $\mathcal A_R$ the space of coefficient sequences with
\[
 |f|_R=\sum_{n\ge0}R^n\|f_n\|_2<\infty .
\]
Write $P_t(f)=\sum_n W(t)(f_n)$ for their evaluation when $R\ge4$. In this notation $P_t$ has norm at most one by Lemma~\ref{bounds}.
\end{defn}

We use these spaces only as normed spaces of coefficients. No multiplication estimate in the same norm is needed.

\begin{lem}\label{scale}
For $8\le R\le12$ and any homogeneous input $f_n$ we have
\[
 |B_t f_n|_R\le\frac{n}{100} R^n\|f_n\|_2.
\]
Consequently $B_t:\mathcal A_R\to\mathcal A_r$ is continuous in $t$ in operator norm for $8\le r<R\le12$, with norm at most $12/(100(R-r))$.
\end{lem}
\begin{proof}
Fix the marked position, the lengths $P,Q$ of $p,q$ and the lengths $l,k,j$ of $r,h,s$ in Theorem~\ref{cancel}. Put $m=l+k+j$ and denote by $v_m$ the degree $m$ coefficients with the index $i$ included. The output has degree $n-1-P-Q+k$. Its Euclidean norm for these choices is bounded by
\[
 2^{P+l+Q+j}\|f_n\|_2\cdot\|v_m\|_2 .
\]
Indeed apply the 2 moment matrices on the pieces $p,q$, with reversals as needed, and contract the resulting indices and $i$ against the second tensor. Lemma~\ref{bounds} and Cauchy-Schwarz give the estimate.

There are $n$ choices of the marked position. Dividing the resulting estimate by $nR^n\|f_n\|_2$ for a nonzero input of positive degree and extending the geometric sums gives at most
\[
 \frac1R\left(1-\frac2R\right)^{-4}\sum_{m\ge1} R^m\|v_m\|_2
 \le\frac{1}{128R}\left(1-\frac2R\right)^{-4}
 \left(1-\frac{R^2}{32^2}\right)^{-1/2}<\frac1{100}.
\]
The 4 sums concern $P,Q,l,j$. For the last bound we used Proposition~\ref{velocity}. The empty input gives zero. Finally $n(r/R)^n\le R/(R-r)$, and the same expression tends to zero with $n$. We can therefore truncate the input degrees uniformly and then the degrees of the velocity, proving the asserted continuity.
\end{proof}

\section{Transport and free sums}

We now solve the differential equation on coefficients. The inverses will be obtained by following the same equation backwards. We give the details to make clear where convergence in $C^*$-norm enters.

\begin{prop}\label{evolution}
For $s,t\in[0,1]$ the equation $f'=-B_t f$ has evolution maps $U(t,s)$ given on polynomial inputs by the iterated integral series. They act boundedly from $\mathcal A_{12}$ to $\mathcal A_{10}$ and from $\mathcal A_{10}$ to $\mathcal A_8$. On $\mathcal A_{12}$ we have
\[
 U(s,t)U(t,s)f=f
\]
as an identity in $\mathcal A_8$.
\end{prop}
\begin{proof}
Take the identity plus the series whose term of order $l$ is
\[
 (-1)^l\int_s^t dt_1\int_s^{t_1}dt_2\ldots\int_s^{t_{l-1}}dt_l\,
 B_{t_1}\ldots B_{t_l}.
\]
The integrals are oriented, so this applies in either direction. For a loss of radius $b$ split the loss equally between the $l$ operators. The norm of the term is bounded by
\[
 \frac{1}{l!}\left(\frac{12l|t-s|}{100b}\right)^l
 \le\left(\frac{12 e}{100b}\right)^l.
\]
This gives uniform convergence even for $b=1$. Differentiation of the endpoints is valid with an additional loss of one unit of radius. It gives $\partial_t U(t,s)=-B_tU(t,s)$ and $\partial_s U(t,s)=U(t,s)B_s$. Splitting the total loss of $4$ units between the 2 factors, the derivative of $U(s,t)U(t,s)$ is zero. At $t=s$ the product is the identity.
\end{proof}

\begin{thm}\label{transport}
Let $X_1,\ldots,X_d$ be centered self-adjoint elements with covariance $1_d$ and faithful tracial law. If $\sum_{n\ge3}n^2\,64^n\|K_n\|_2\le1$, there is a trace-preserving isomorphism
\[
 C^*(X_1,\ldots,X_d)\simeq C^*(S_1,\ldots,S_d)
\]
for a standard free semicircular family. It extends to the von Neumann algebras and can be taken equivariant for simultaneous sign change when the law is even.
\end{thm}
\begin{proof}
Starting with finitely supported sequences $f^j$ at time $s$, put $f^j(t)=U(t,s)f^j$. We claim that all joint $*$-moments of $P_t(f^j(t))$ are constant. Let $Q_l$ cut the coefficients off at degree $l$. With these cutoffs every factor is polynomial. By Theorem~\ref{cancel} the derivative of a moment is a sum in which one factor at a time is replaced by
\[
 P_t\big(Q_l(f^j)'(t)+B_t Q_l f^j(t)\big)
\]
or its adjoint. The adjoint rule holds because the velocity is self-adjoint. The expression in parentheses tends uniformly to zero in $\mathcal A_8$. Indeed the paths are continuous in $\mathcal A_{10}$ and continuously differentiable in $\mathcal A_9$, the cutoffs converge uniformly on compact sets in these spaces, and Lemma~\ref{scale} applies. The other factors remain uniformly bounded in operator norm. Integration and passage to the limit prove the claim.

Thus the assignment $P_s(f)\to P_t(U(t,s)f)$ on polynomials preserves all joint $*$-moments. It respects every algebraic relation, since the trace of the square of the absolute value of a relation is zero and the target trace is faithful. In particular it is a unital $*$-homomorphism. It is isometric by taking high moments of $P^*P$. Extend it to the generated $C^*$-algebra.

Construct the map in the reverse direction in the same way. On inputs in $\mathcal A_{10}$ the polynomial formula for the reverse map still holds, by truncation, boundedness into $\mathcal A_8$ and norm convergence of evaluation. Proposition~\ref{evolution} therefore gives inverse maps. Taking $s=0,t=1$ proves the assertion, including the normal extension by the tracial GNS construction. In the even case the odd choice of velocity preserves parity in the differential equation, giving equivariance.
\end{proof}

One consequence concerns the free central limit theorem. We take freeness between the copies of a family, with arbitrary dependence inside each copy.

\begin{cor}\label{clt}
Let $X^{(1)},X^{(2)},\ldots$ be free copies of a bounded centered self-adjoint family of size $d$ and covariance $1_d$ in a faithful tracial space. Put
\[
 Y^{(k)}=\frac{X^{(1)}+\ldots+X^{(k)}}{\sqrt k}.
\]
For all sufficiently large $k$, the algebra $C^*(Y^{(k)})$ is trace-preservingly isomorphic to that of $d$ standard free semicirculars. In particular $W^*(Y^{(k)})\simeq L(F_d)$.
\end{cor}
\begin{proof}
The moment-cumulant inversion formula gives $\|K_n(X^{(1)})\|_2\le C^n$ for some $C$ depending on the family. Indeed the moments are bounded exponentially, the number of partitions and the absolute M\"obius coefficients are each at most $4^n$, and the square root of the number of entries is $d^{n/2}$. The higher cumulants of $Y^{(k)}$ are multiplied by $k^{1-n/2}$. The sum in Theorem~\ref{transport} tends to zero by the geometric series estimate. The von Neumann algebra of the semicircular system is $L(F_d)$ by \cite{vcirc}.
\end{proof}

For example, one can take for $X^{(1)}$ the $d$ functions on the classical cube $\{-1,1\}^d$ given by the individual signs, with the uniform measure. Each summand then consists of commuting symmetries. The normalized sums eventually generate the semicircular algebra, even though each individual sum still has fourth cumulant $-1/k$. The fourth cumulant tensor of $Y^{(k)}$ has norm $d/k$, so here our criterion requires $k$ to be at least a large multiple of $d$.

For $d=1$ the corollary follows from the superconvergence theorem of Bercovici and Voiculescu \cite{bvsuper}. For $d\ge2$ the known results concern the rate of convergence of the distributions, see \cite{ms}.

There is a quantitative version of the transport assertion. The estimate concerns all the generators together and will be useful when their number grows.

\begin{prop}\label{coupling}
Under the assumptions of Theorem~\ref{transport} put
\[
 M=\sum_{n\ge3} n^2\,64^n\|K_n\|_2.
\]
There are standard free semicirculars $s_i$ in $C^*(X)$ generating it and satisfying
\[
 \left(\sum_i\|s_i-X_i\|^2\right)^{1/2}\le M .
\]
Here the norms inside the sum are operator norms. The choice respects simultaneous sign change for even laws.
\end{prop}
\begin{proof}
Use the map from time zero to time one, and call the images of the semicirculars $s_i$. The coefficient vectors for the original generators are $e_i$ at both ends because the path is centered. If $v_i(t)$ denotes the coefficient vector of the velocity, we have $B_t e_i=v_i(t)$ by differentiation of $W_i$. In particular the first integration already gives a family of small total norm.

More explicitly, the bound in Proposition~\ref{velocity} gives
\[
 \left(\sum_i |v_i(t)|_{12}^2\right)^{1/2}
 \le \left(1-\frac{12^2}{32^2}\right)^{-1/2}\frac M{128}
 \le \frac M{100}.
\]
In the ordered integral expansion, integrate the earliest time last. This gives
\[
 U(1,0)e_i-e_i=-\int_0^1 U(1,t)v_i(t)\,dt.
\]
By the series estimate with loss $2$ in Proposition~\ref{evolution}, the operators on the right have norm at most $2$ from $\mathcal A_{12}$ to $\mathcal A_{10}$. Evaluate at time one, apply the triangle inequality in the Euclidean sum of the operator norms and use the preceding bound. This gives even $2M/100$.
\end{proof}

For the normalized sums in Corollary~\ref{clt} the resulting bound is $O(k^{-1/2})$. It is $O(k^{-1})$ if the third cumulants vanish. The estimates follow by summing the exponential majorant in the proof of that corollary.

\section{A uniform Gram matrix estimate}

We return to the inverse matrices $B_m(z)$ of Theorem~\ref{haar}. For fixed $m$ one can expand at zero by a geometric series. The radius supplied by a direct bound on the off-diagonal row sums deteriorates as $m$ grows. We need a single disk and an exponential bound there. The approach below uses the path basis for Temperley-Lieb diagrams. For dual bases and Laurent expansions in the same calculus see Brannan and Collins \cite{dual}.

\begin{thm}\label{gram}
The matrices $B_m(z)$ are analytic on a neighborhood of the closed disk $|z|\le1/4$. On that disk we have
\[
 \sum_{p,q\in NC_2(2m)}|B_m(z)_{pq}|\le 12^m .
\]
This bound applies simultaneously in all degrees.
\end{thm}
\begin{proof}
We first work at an integer $N\ge4$. In this section put $H=\mathbb C^N$. A cup inserts $T=\sum_{i=1}^N e_i\otimes e_i$ in 2 neighboring positions. Write $T_j$ for insertion in positions $j,j+1$, with the tensor power understood. Its adjoint contracts these positions. Let
\[
 H_k=\bigcap_{j=1}^{k-1}\ker T_j^*\subset H^{\otimes k},\qquad
 H_0=\mathbb C,\quad H_1=H.
\]
To follow paths in the tensor powers we use the inclusion $H_{k+1}\subset H_k\otimes H$ and a second map into the same space.

Put $D_{-1}=0,D_0=1$, $D_k=ND_{k-1}-D_{k-2}$. For $k\ge1$ define
\[
 J_k:H_{k-1}\to H^{\otimes(k+1)},\qquad
 J_k=\sum_{i=1}^k(-1)^{k-i}\frac{D_{i-1}}{D_{k-1}}\,T_i\big|_{H_{k-1}} .
\]
On $H_{k-1}$ the operator $T_j^* T_i$ is $N$ times the identity at $i=j$, the identity at $|i-j|=1$, and zero otherwise. The last case contracts 2 original neighboring legs. The recurrence gives
\[
 T_j^*J_k=0\quad(j<k),\qquad T_k^*J_k=\frac{D_k}{D_{k-1}}\,1.
\]
Consequently $J_k$ lands in $H_k\otimes H$, orthogonally to $H_{k+1}$, and $J_k^*J_k=(D_k/D_{k-1})1$.

For a path of $n$ up and down steps from $0$ to $k$ staying above or on the axis, construct a map $V:H_k\to H^{\otimes n}$. Start with the identity at height zero. At an up step use $V\otimes1$ restricted to $H_{k+1}$, and at a down step use $(V\otimes1)J_k$, where $k$ is the height before the step. Every map is a scalar times an isometry, with squared scale the product of $D_k/D_{k-1}$ over its down steps. Any 2 different paths of the same length have orthogonal ranges, by their first different step.

At length $2m$ and final height zero we have orthogonal vectors $V_\gamma(1)$ indexed by Dyck paths $\gamma$. They are linear combinations of the pairing vectors $\delta_p$. To see this at intermediate steps, draw partial pairings with $k$ open strings going to the input legs in order, and restrict their maps to $H_k$. An up step appends an open string. In a down step the term $T_i$ joins the $i$-th and $(i+1)$-st open strings after appending one. These are neighbors among the open strings, so no crossing or closed loop is introduced. This also proves that the expansion can be performed without expanding any orthogonal projection.

Let $c_\gamma$ be the resulting coefficient column in the pairing basis. The number of paths is the number of pairings, by the usual opening and closing of pairs. Orthogonality in the original Gram matrix now gives
\[
 B_m(1/N)=\sum_\gamma c_\gamma c_\gamma^t
 \prod_{\text{down steps from }k}\frac{N D_{k-1}}{D_k}.
\]
Indeed the Gram matrix in Theorem~\ref{haar} is the original one divided by $N^m$.

This is a rational identity, so we can substitute $N=1/z$. For $\rho_k=D_{k-1}/D_k$ we have $\rho_0=0$ and
\[
 \rho_k=\frac{z}{1-z\rho_{k-1}},\qquad
 |\rho_k|\le\frac13,\qquad |\rho_k/z|\le\frac43
\]
on the disk, by induction with the removable value at zero. Each ratio $D_{i-1}/D_{k-1}$ equals $\rho_i\ldots\rho_{k-1}$, with empty product one. Thus the sum of absolute coefficients at a down step is at most $3/2$. We obtain $\|c_\gamma\|_1\le(3/2)^m$. There are at most $4^m$ paths, giving the bound
$4^m(3/2)^{2m}(4/3)^m=12^m$. All denominators in this construction stay away from zero on the disk in the displayed recursion, proving analyticity as well.
\end{proof}

The program gram.py samples the circle $|z|=1/4$ at $48$ equally spaced points. For $m\le7$ the largest sum observed is less than $3.7^m$. What matters for us is the uniformity in $m$.

\section{Cumulants and free products}

We next pass from moments to cumulants. The free cumulants are obtained from the moments by M\"obius inversion over the noncrossing partitions. We will see that, for the entries of $O_N^+$, the inversion can be performed over all partitions as well. This will make available, in the next section, the usual counting of connected objects.

\begin{defn}
For a partition $\sigma$ of $\{1,\ldots,2m\}$, not necessarily noncrossing, let $\mathcal P_\sigma$ consist of the noncrossing pairings finer than $\sigma$. On this set take the matrix with entries $z^{m-l(p,q)}$, invert it and extend the inverse by zero off $\mathcal P_\sigma\times\mathcal P_\sigma$. Call the result $B_\sigma(z)$, taking zero for an empty set. Define
\[
 C_m(z)=\sum_{\pi\in NC(2m)}\mu(\pi,1_{2m}) B_\pi(z),
\]
where $\mu$ is the M\"obius function of $NC(2m)$ and $1_{2m}$ is the one-block partition.
\end{defn}

Notice that the restriction is made before inversion. This is what allows us to use the cumulant formula.

\begin{prop}\label{cumulant}
The free cumulant of order $2m$ of the scaled entries of $O_N^+$ is
\[
 K_{(i_1j_1)\ldots(i_{2m}j_{2m})}
 =\sum_{p,q\in NC_2(2m)} C_m(1/N)_{pq}\delta_p(i)\delta_q(j).
\]
In particular $C_m$ is analytic on a neighborhood of the closed disk $|z|\le1/4$.
\end{prop}
\begin{proof}
If all blocks of $\pi$ are even, the pairings in $\mathcal P_\pi$ are chosen independently on those blocks. The power $m-l(p,q)$ adds over the blocks, so the restricted Gram matrix is a tensor product and so is its inverse. Thus the formula with $B_\pi$ gives the product of the moments over the blocks of $\pi$. A block of odd size gives zero on both sides. M\"obius inversion now gives the formula.

Each tensor product is analytic on a neighborhood of the disk by Theorem~\ref{gram}. The sum is finite, proving analyticity.
\end{proof}

More generally, for $\rho\in NC(2m)$ with even blocks let $C_\rho(z)$ be the tensor product of the matrices $C_{|V|/2}(z)$ over the blocks $V$ of $\rho$, regarded as a matrix supported on $\mathcal P_\rho\times\mathcal P_\rho$. Here $C_1=1$. When $\rho$ has an odd block we put $C_\rho=0$. By the above proof these matrices compute the products of cumulants along the blocks of $\rho$, and we have $B_\pi=\sum_{\rho\le\pi}C_\rho$ for any $\pi\in NC(2m)$. The point is that this holds for the crossing partitions too.

\begin{thm}\label{freeproduct}
For every partition $\sigma$ of $\{1,\ldots,2m\}$ we have
\[
 B_\sigma(z)=\sum_{\rho\in NC(2m),\ \rho\le\sigma}C_\rho(z).
\]
Consequently $C_m(z)=\sum_\sigma\mu_P(\sigma,1_{2m})B_\sigma(z)$, where the sum is over all the partitions of $\{1,\ldots,2m\}$ and $\mu_P$ is the M\"obius function of their lattice.
\end{thm}
\begin{proof}
Both sides being rational, it is enough to prove the first formula at $z=1/N$, with $N\ge2$ an integer. Let $k$ be the number of blocks of $\sigma$ and consider the free product of $k$ copies of $O_N^+$, in the sense of \cite{wang}. Its Haar state $h$ is the free product of the Haar states, so the fundamental matrices $u^{(1)},\ldots,u^{(k)}$ of the copies are free, each with the law of $u$. Number the blocks of $\sigma$, write $c_s$ for the number of the block containing $s$ and consider the corepresentation
\[
 w=u^{(c_1)}\otimes\ldots\otimes u^{(c_{2m})}.
\]
By \cite{woronowicz} the matrix $Q=(id\otimes h)(w)$ is the orthogonal projection onto the fixed vectors of $w$. Its entries are the mixed moments $h(u^{(c_1)}_{i_1j_1}\ldots u^{(c_{2m})}_{i_{2m}j_{2m}})$, and we can compute them in $2$ ways.

Since mixed free cumulants vanish \cite{ns}, the moment-cumulant formula for these moments contains only the partitions $\rho\le\sigma$. Proposition~\ref{cumulant}, applied to the blocks, gives
\[
 N^mQ_{ij}=\sum_{\rho\in NC(2m),\ \rho\le\sigma}\ \sum_{p,q}C_\rho(1/N)_{pq}\,\delta_p(i)\delta_q(j).
\]
In particular the range of $Q$ is contained in the span $F_\sigma$ of the vectors $\delta_p$ with $p\in\mathcal P_\sigma$. Conversely each such vector is fixed by $w$. Indeed a noncrossing pairing contains a pair of neighbors, the vector $\sum_ie_i\otimes e_i$ is fixed by each $u^{(c)}\otimes u^{(c)}$, and we can remove this pair and continue. Thus $Q$ is the projection onto $F_\sigma$. The vectors $\delta_p$ being linearly independent, the formula for a projection in a basis, used as in the proof of Theorem~\ref{haar}, gives the same expression with $B_\sigma(1/N)$ in place of the sum over $\rho$, and the matrices of coefficients must coincide.

For the last assertion insert the first formula. The coefficient of $C_\rho$ is then the sum of the numbers $\mu_P(\sigma,1_{2m})$ over all $\sigma\ge\rho$. This is $1$ for $\rho=1_{2m}$ and $0$ otherwise.
\end{proof}

The second formula is the expression of the free cumulants in terms of free copies, which is valid for any family, see Lehner \cite{lehner}. What is specific to the present situation is that the mixed moments of the free copies are again given by inverse Gram matrices. Both formulas can be tested with the program partitions.py, which goes through the $6556$ partitions with even blocks at $m=5$.

\section{Connected paths of pairings}

Theorem~\ref{freeproduct} allows us to use ordinary connectivity. We first use chains of pairings to estimate the order of vanishing. We then use a different expansion, in which all the contributions at any given degree have the same sign. For a permutation $g$ of a set with $n$ points we write $|g|$ for $n$ minus its number of cycles.

\begin{lem}\label{hurwitz}
Let $h_1,\ldots,h_r$ be permutations of a set with $n$ points satisfying $h_1\ldots h_r=1$, and let $s$ be the number of orbits of the group that they generate. Then
\[
 |h_1|+\ldots+|h_r|\ge2(n-s).
\]
This is the positivity of the genus in the Riemann-Hurwitz formula.
\end{lem}
\begin{proof}
See \cite{lz}. Here is the elementary argument. Write each $h_i$ as a product of $|h_i|$ transpositions, each exchanging $2$ points of a cycle of $h_i$. We obtain $T=\sum_i|h_i|$ transpositions with product $1$, and the connected components of their graph are the above orbits. Multiply them one at a time. Each step either splits a cycle of the partial product or merges $2$ cycles. Since we start and end with $n$ cycles, there are $T/2$ steps of each kind. When a transposition joins $2$ components of the graph of the preceding ones, its points lie in different cycles of the partial product, so the step is a merge. There are $n-s$ such steps.
\end{proof}

The estimate that we need concerns the order of vanishing at zero of the entries of $C_m$. It must improve with the number of loops of the $2$ pairings. This is needed even on the diagonal, where each loop leaves an entry index free.

\begin{thm}\label{order}
Let $m\ge1$ and $p,q\in NC_2(2m)$. In the Taylor series of $C_m(z)_{pq}$ the coefficient of $z^b$ vanishes whenever
\[
 b<m-2+l(p,q).
\]
In particular the series starts in degree at least $m-1+j$ when $p\ne q$ have $j$ common pairs, and in degree at least $2m-2$ when $p=q$.
\end{thm}
\begin{proof}
On the finite set $\mathcal P_\sigma$ use the formal geometric expansion of the inverse at zero. A term corresponds to a chain
\[
 p=p_0,p_1,\ldots,p_k=q,\qquad p_{i-1}\ne p_i,
\]
all of whose members refine $\sigma$. Its weight is $(-1)^k z^b$, with
\[
 b=\sum_{i=1}^k (m-l(p_{i-1},p_i)).
\]
Each step costs at least one, so only finitely many chains contribute in a given degree. After summation over $\sigma$ as in Theorem~\ref{freeproduct}, M\"obius inversion retains precisely the chains whose join in the lattice of all partitions is $1_{2m}$.

Regard the pairings as involutions without fixed points. The condition on the chain is then that the group $\Gamma$ generated by $p_0,\ldots,p_k$ is transitive. Put $g_i=p_{i-1}p_i$. An alternating cycle of length $2r$ of $p_{i-1},p_i$ consists of $2$ cycles of length $r$ of $g_i$, so $|g_i|=2(m-l(p_{i-1},p_i))$, and the sum of these numbers is $2b$. Similarly $|pq|=2(m-l(p,q))$. Let $H$ be the group generated by the $g_i$. It contains $g_1\ldots g_k=pq$, and $\Gamma$ is generated by $p$ and $H$. Moreover
\[
 p\,g_i\,p=(g_1\ldots g_{i-1})(g_1\ldots g_i)^{-1},
\]
so $H$ is normal of index at most $2$ in $\Gamma$, and therefore has at most $2$ orbits. Lemma~\ref{hurwitz} applied to the permutations $g_1,\ldots,g_k,(pq)^{-1}$ gives $2b+2(m-l(p,q))\ge2(2m-2)$, which is the first assertion. For the second one observe that $l(p,q)\ge j+1$ when $p\ne q$, and that $l(p,q)=m$ when $p=q$.
\end{proof}

At order $4$ the 2 different pairings have one loop and their coefficient starts in degree one. For equal pairings the coefficient starts in degree $2$. These are exactly the 2 orders in Proposition~\ref{fourth}. In general, the program order.py computes the initial Taylor coefficients in integer arithmetic, and finds that the bound of Theorem~\ref{order} is attained for all the pairs with $m\le4$, and for $1754$ of the $1764$ pairs at $m=5$.

It is instructive to see what happens without Theorem~\ref{freeproduct}. Take $m=4$ and the pairings $p=(18)(27)(36)(45)$, $q=(14)(23)(58)(67)$, which have $2$ loops. The blocks $\{1,4,5,8\}$ and $\{2,3,6,7\}$ of their ordinary join cross, so their join in $NC(8)$ is the one-block partition, and the chain $p,q$, of cost $2$, does appear in the sum over the noncrossing partitions. It is cancelled there by the chain $p,r,q$ with $r=(18)(23)(45)(67)$, and the series of $C_4(z)_{pq}$ starts with $z^4$, as it should.

We now count the coefficients themselves. We adapt the Weingarten graph of Brannan and Collins \cite{dual} to the restrictions imposed by a partition $\sigma$. All points keep their original labels, even when some of their neighbors are deleted.

\begin{defn}
A path starts at $(p,q)$ and ends at the pair of empty pairings. At any stage let $e$ be the leftmost pair of the first pairing whose endpoints are consecutive among the remaining points. For a noncrossing pairing $t$ let $f_e(t)$ be obtained by pairing the endpoints of $e$ and pairing their former partners together, with $f_e(t)=t$ if $e\in t$. From $(p,q)$ the allowed steps are
\[
 (p,q)\to(p-e,q-e)\quad(e\in q),\qquad
 (p,q)\to(t,q)\quad(t\ne p,\ f_e(t)=p).
\]
Call these steps deletions and moves, respectively. A path is connected if the graph on the original points formed by all pairs occurring in either pairing along the path is connected.
\end{defn}

The map $f_e$ preserves noncrossing because the endpoints are neighbors. Every path from $2m$ points has $m$ deletions. In particular there are only finitely many paths with a prescribed number of moves.

\begin{thm}\label{paths}
Write $h_b(p,q)$ for the number of connected paths with $b$ moves. We have
\[
 C_m(z)_{pq}=\sum_{b\ge0}(-z)^b h_b(p,q),\qquad
 \sum_{p,q}|C_m(z)_{pq}|\le12^m
\]
on $|z|\le1/4$. In particular, with $b=m-2+l(p,q)$, the coefficient of degree $b$ is $(-1)^b h_b(p,q)$.
\end{thm}
\begin{proof}
Color the points by the blocks of $\sigma$. Assume first that $p,q\le\sigma$, so that all pairs have endpoints of the same color. Let $\sigma'$ be the restriction after deleting $e$. We claim that
\[
 B_\sigma(z)_{pq}=
 1_{e\in q} B_{\sigma'}(z)_{p-e,q-e}
 -z\sum_{\substack{t\in\mathcal P_\sigma,\ t\ne p\\ f_e(t)=p}}B_\sigma(z)_{tq},
\]
where the first term is omitted when $e\notin q$, and the empty inverse is $1$.

Indeed, write $G_\sigma$ for the restricted Gram matrix, acting only on $\mathcal P_\sigma$. Take the rows $r$ containing $e$ in the equations $G_\sigma B_\sigma=1$. For any column $t\in\mathcal P_\sigma$ the pairing $f_e(t)$ still respects the colors. The loop through $e$ disappears on deletion if $e\in t$, and is shortened otherwise. Hence
\[
 l(r,t)=l(r-e,f_e(t)-e)+1_{e\in t}.
\]
Thus the column on these rows is the column of $G_{\sigma'}$ indexed by $f_e(t)-e$, multiplied by $1$ or $z$ according as $e\in t$ or $e\notin t$. Multiplication by $B_{\sigma'}$ on the left gives the claimed recursion.

Iterating in formal power series counts paths with weight $(-z)^b$, subject to the condition that all their pairs respect the colors. The choice of $e$ is independent of the colors. For a fixed path with component partition $\rho$, the allowed colorings are precisely the $\sigma\ge\rho$. The sum of $\mu_P(\sigma,1_{2m})$ over these partitions is $1$ if the path is connected and $0$ otherwise. Theorem~\ref{freeproduct} proves the coefficient formula.

With one color we count all paths in $B_m$. At $z=-1/4$ all terms are positive or zero, and the series converges by Theorem~\ref{gram}. The connected paths form a subset. This gives
\[
 |C_m(z)_{pq}|\le C_m(-1/4)_{pq}\le B_m(-1/4)_{pq}
\]
on the disk. Summing and applying Theorem~\ref{gram} gives the bound.
\end{proof}

Thus the maxima of both sums of absolute entries are attained at $-1/4$. The program chains.py gives a value below $2^m$ for the cumulant matrix at $m\le6$. It also compares the result with direct moment inversion. The program paths.py checks the path counts against the coefficients obtained by inversion through degree $2m$ at $m\le5$.

For a single entry the indicators are all $1$, so we must sum over $p,q$. In the first possible degree $m-1$ only pairs with one loop contribute. The law of one entry computed in \cite{bcz} allows us to perform this sum in all degrees.

\begin{thm}\label{single}
At each fixed $m\ge1$ we have
\[
 K_{2m}(\sqrt N\,u_{11})=(-1)^{m-1}a_m N^{1-m}+O(N^{-m}),
 \qquad f(x)=\sum_{m\ge1}a_mx^{m-1}=1+xf(x)^2(1+f(x)).
\]
In particular $a_m>0$ for every $m$, and the exponent $m-1$ is attained.
\end{thm}
\begin{proof}
Put $w=\sqrt{N+2}\,u_{11}$ and take $-1<q<0$ with $q+q^{-1}=-N$. Write $H$ for the Cauchy transform $H(\zeta)=\tau((\zeta-w)^{-1})$. The circular density formula of \cite{bcz} gives
\[
 H(z+z^{-1})=z A_q(z^2),\qquad
 A_q(t)=\frac{1+q}{1-q}
 \left(1+2(1+t)\sum_{j\ge1}\frac{(-q)^j}{1+q^jt}\right).
\]
Indeed the law of $w$ is the image under $v\to v+v^{-1}$ of the measure on the circle with density $(G(v)+G(v^{-1}))/2$, where $G(v)=(1-v^2)A_q(v^2)$. The resolvent on the circle equals
\[
 \frac{z}{1-z^2}\left(1+\sum_{j\ge1}z^j(v^j+v^{-j})\right)
\]
for $|z|<1$. Integrating gives $zG(z)/(1-z^2)$ as claimed.

Set $K_q(t)=\sum_{m\ge1}K_{2m}(w)t^{m-1}$. The inverse Cauchy transform is $H^{-1}(y)=y^{-1}+yK_q(y^2)$ by the free cumulant formula \cite{ns}. Substitution and multiplication by $A_q(t)$ give
\[
 (1+t)A_q(t)=1+t A_q(t)^2 K_q(tA_q(t)^2).
\]
We now substitute $t=s/q$ as a formal change of variables. With $B_q(s)=A_q(s/q)$ this reads
\[
 K_q\left(\frac{sB_q(s)^2}{q}\right)=
 \frac{(q+s)B_q(s)-q}{s B_q(s)^2}.
\]
The numerator on the right vanishes at $s=0$ since $B_q(0)=1$. All limits below are coefficientwise. In $B_q$ only the term $j=1$ of the sum contributes in the limit, giving $B_0(s)=(1-s)/(1+s)$. By Theorem~\ref{order} and rationality in $1/N$, $K_q(x/q)$ has a limit $f(x)$ since $q\sim-1/N$. The change of scale from $\sqrt N$ to $\sqrt{N+2}$ does not affect the leading coefficients. Therefore
\[
 f(sB_0(s)^2)=1/B_0(s).
\]
Writing $x=sB_0(s)^2$ gives $s=xf(x)^2$ and $f(x)-1=s(1+f(x))$. This proves the equation and positivity follows by induction.
\end{proof}

The first values are $1,2,10,66,498,4066$. The program entry.py recovers them directly from the matrices and checks the equation through degree $5$.

\section{Counting rectangles}

Let $E\subset\{1,\ldots,N\}^2$ contain at least one position and put $d=|E|$, $A_{ij}=1_{(i,j)\in E}$. Throughout this section $K_n$ is the cumulant tensor of $X=(\sqrt N\,u_{ij})_{(i,j)\in E}$. Recall that the Euclidean norm includes all the indices, so the estimate has to pay for every choice of positions.

\begin{defn}
Put $R_r=Tr((AA^t)^r)$ and $R=R_2$. Thus $R_1=d$ and $R$ counts ordered rectangles, including those with equal rows or equal columns. We use the parameter
\[
 \theta=\frac{R^{1/4}}{\sqrt N}.
\]
It depends on the set $E$ as well as on the ambient size.
\end{defn}

These traces appear when restricting to $E$ the indicators of Proposition~\ref{cumulant}.

\begin{lem}\label{cycles}
Let $2r_1,\ldots,2r_k$ be the lengths of the alternating cycles of $p,q$. For the tensor $I_{pq}$ with entries $\delta_p(i)\delta_q(j)$ on $E^{2m}$ we have
\[
 \|I_{pq}\|_2^2=\prod_{a=1}^k R_{r_a}.
\]
In particular $\|I_{pq}\|_2\le R^{(m+j)/4}$ when $p,q$ have $j$ common pairs.
\end{lem}
\begin{proof}
Each row label is constant on a pair of $p$ and each column label on a pair of $q$. Following a cycle amounts to making a closed walk of length $2r$ in the bipartite graph of $A$, starting on the row side. The positions of the cycle are fixed, so the number of choices is $Tr((AA^t)^r)$ without any division by symmetries. Choices on different cycles are independent, even when labels repeat.

For $r\ge2$ the eigenvalues of $AA^t$ give $R_r\le R^{r/2}$. The $j$ common pairs give $d^j$. Hence the squared norm is at most $d^j R^{(m-j)/2}$. Use $d\le R$, since a single selected position yields a rectangle.
\end{proof}

We can now combine this with Theorem~\ref{order}. With respect to what the common pairs alone would give, the gain is a factor $(4/N)^{(m-2)/2}$ at order $2m$.

\begin{thm}\label{allorders}
If $N\ge4$ and $2\theta\le1$, we have
\[
 \|K_{2m}\|_2\le (24\theta)^m\left(\frac4N\right)^{(m-2)/2}\qquad (m\ge2).
\]
The bound is uniform in the number and arrangement of the selected positions. The odd cumulants vanish.
\end{thm}
\begin{proof}
For each $p,q$ put $b_{pq}=m-2+l(p,q)$. Apply the maximum principle to the matrix with entries
\[
 (4z)^{-b_{pq}}C_m(z)_{pq}.
\]
Its singularities at zero are removable by Theorem~\ref{order}. On the boundary of the disk of radius $1/4$ the sum of absolute values is at most $12^m$ by Theorem~\ref{paths}. The same holds inside by applying the scalar maximum principle to all linear combinations with coefficients of modulus at most one.

At $z=1/N$ we restore the removed powers and use Lemma~\ref{cycles}. If $p\ne q$ have $j$ common pairs then $b_{pq}\ge m-1+j$, and the cost of the entry is at most
\[
 (4/N)^{m-1+j}R^{(m+j)/4}
 =\frac N4\left(\frac{4\theta}{\sqrt N}\right)^{m+j}
 \le\frac N4\left(\frac{4\theta}{\sqrt N}\right)^m
 =(2\theta)^m\left(\frac4N\right)^{(m-2)/2}.
\]
Here we used $4\theta\le2\le\sqrt N$. If $p=q$ the cost is $(4/N)^{2m-2}R^{m/2}=(2\theta)^{2m}(4/N)^{m-2}$, which is smaller. The triangle inequality in the cumulant formula proves the estimate. The odd cumulants vanish by the sign symmetry of the real matrix.
\end{proof}

In this family the smallness assumption can actually be read off from the fourth cumulant alone, in the spirit of the fourth moment theorems on the Wigner chaos \cite{knps}.

\begin{prop}\label{fourthtest}
For $N\ge8$ we have
\[
 \frac12\theta^2\le\|K_4\|_2\le3\theta^2.
\]
Moreover, for each fixed $B>0$ we have
\[
 \sum_{n\ge6} n^2 B^n\|K_n\|_2\to0
\]
as $N\to\infty$, uniformly over all the sets $E$ with $2\theta\le1$.
\end{prop}
\begin{proof}
The 2 mixed indicators in Proposition~\ref{fourth} have entries in $\{0,1\}$ and norm $\sqrt R$. Their sum has norm between $\sqrt{2R}$ and $2\sqrt R$. Each unmixed indicator has norm $d$. Thus
\[
 \frac{N\sqrt{2R}-2d}{N^2-1}\le\|K_4\|_2
 \le\frac{2N\sqrt R+2d}{N^2-1}.
\]
Since $d^2=(Tr(AA^t))^2\le N R$ by Cauchy-Schwarz, we get the stated bounds, using $(2+2/\sqrt N)/(1-N^{-2})<3$ for $N\ge8$. For the last assertion, by Theorem~\ref{allorders} the term with $n=2m$ is at most $4m^2(12B^2)^m(4/N)^{(m-2)/2}$, and we can sum over $m\ge3$.
\end{proof}

For the diagonal we can give the exact leading term in every degree. Take $E=\{(i,i)\mid 1\le i\le N\}$. By Theorem~\ref{single}, for fixed $m\ge2$ the $N$ constant index strings contribute $a_m N^{3/2-m}(1+O(1/N))$ in Euclidean norm. On the other strings only $p,q$ with $l=l(p,q)\ge2$ can contribute. Each indicator has norm at most $N^{l/2}$, so Theorem~\ref{order} bounds the contribution of this pair by $O(N^{2-m-l/2})$. There are finitely many pairs at fixed $m$, and hence
\[
 \|K_{2m}\|_2\sim a_m N^{3/2-m}.
\]
The program diagonal.py evaluates the norms numerically for $m\le4$.

\section{The real and complex algebras}

We now identify the algebras obtained from the marked positions. All the ranks below refer to explicit realizations. We use $F_l$ for the free group on $l$ generators, including $F_1=\mathbb Z$. The results with ranks do not use the isomorphism of free group factors.

\begin{thm}\label{real}
Put $c=10^{-18}$. If $d=|E|\ge1$ and $R(E)\le cN^2$, then $C^*(u_E)$ is trace-preservingly isomorphic to the algebra of $d$ free standard semicirculars, equivariantly for the simultaneous sign change. Moreover
\[
 \begin{split}
 W^*(u_E)&\simeq L(F_d),\\
 W^*(u_e u_f\mid e,f\in E)&\simeq L(F_{2d-1}).
 \end{split}
\]
The second algebra is the fixed algebra for the sign change in the first.
\end{thm}
\begin{proof}
Since $R\ge1$ we have $N\ge10^9$. The scaled entries are centered with covariance $1_d$ by Theorem~\ref{haar}. We check the hypothesis of Theorem~\ref{transport} by separating the fourth cumulant. Since $\theta^2\le10^{-9}$, Proposition~\ref{fourthtest} gives
\[
 16\cdot64^4\|K_4\|_2\le48\cdot64^4\theta^2<0.806 .
\]
Put $x=64^2\cdot24\,\theta<3.11$ and $y=2/\sqrt N<6.33\cdot10^{-5}$. By Theorem~\ref{allorders} the remaining sum is at most
\[
 \sum_{m\ge3}4m^2 x^m y^{m-2}\le37x^3 y<0.071.
\]
Indeed $xy<0.0002$ and consecutive terms have ratio at most $16xy/9$. The odd cumulants vanish. Theorem~\ref{transport} now gives the equivariant isomorphism.

Every even word is a product of words of length $2$. Averaging over the sign change proves the fixed algebra assertion by density. In the semicircular model replace each semicircular variable $S_j$ by the Haar unitary
\[
 a_j=sgn(S_j)\exp\big(\pi i\, H(|S_j|)\big),
\]
where $H$ is the distribution function of the absolute value of a standard semicircular. The sign and absolute value are independent, the latter has continuous strictly increasing distribution function on its support, and $a_j$ recovers both almost everywhere. These are free Haar generators and the automorphism sends each to its negative. In the group basis the fixed algebra is the group algebra of the kernel of the map $F_d\to\mathbb Z_2$ sending every generator to the nontrivial element. Its rank is $2d-1$ by the index formula for free groups.
\end{proof}

The program constants.py evaluates these bounds. By Theorem~\ref{score} the family $\sqrt N\,u_E$ has in this situation a conjugate system in $C^*(u_E)$, and so finite free Fisher information \cite{ventropy}. This is in contrast with the full matrix, whose entries satisfy algebraic relations.

For the unitary case recall the free complexification formula \cite{unitary97}. In a reduced free product take a Haar unitary $z$ free from the whole real matrix. Then $(z u_{ij})$ has the joint $*$-law of the fundamental matrix of $U_N^+$. The common left factor $z$ requires a little care when changing the real generators.

\begin{lem}\label{odd}
Suppose $2$ self-adjoint families $a,b$ generate the same unital $C^*$-algebra and the same automorphism changes the signs of both families. For any unitary $z$ in a larger algebra we have
\[
 C^*(z a_i\mid i)=C^*(z b_j\mid j).
\]
If $b$ is a free standard semicircular family and $z$ is a Haar unitary free from $b$, then $(z b_j)_j$ is a free standard circular family.
\end{lem}
\begin{proof}
Approximating $b_j$ by polynomials in $a$ and taking the odd part gives approximation by odd words. For such a word we have
\[
 z a_{i_1}\ldots a_{i_{2k+1}}
 =(z a_{i_1})(z a_{i_2})^*(z a_{i_3})\ldots
 (z a_{i_{2k}})^*(z a_{i_{2k+1}}).
\]
This gives one inclusion and reversing the roles gives the other.

For the last assertion use the free Wick formula over $W^*(z)$, with covariance $h\to\delta_{ij}\tau(h)1$ for $b_i,b_j$ \cite{ns,vcirc}. In a noncrossing pairing remove a neighboring pair of letters $z b_i$ or $b_i z^*$. Opposite choices give $\delta_{ij}1$ in either order. Equal choices give zero by $\tau(z)=0$. Continuing gives exactly the circular Wick rule.
\end{proof}

\begin{thm}\label{complex}
Under the assumptions of Theorem~\ref{real} we have trace-preserving isomorphisms
\[
 \begin{split}
 C^*(v_E)&\simeq C^*(c_1,\ldots,c_d),\\
 W^*(v_E)&\simeq L(F_{2d}),\\
 W^*(v_e^*v_f\mid e,f\in E)&\simeq L(F_{2d-1}),
 \end{split}
\]
where the $c_i$ form a free standard circular family.
\end{thm}
\begin{proof}
In $C^*(u_E)$ take the semicircular family provided by the inverse of the equivariant identification in Theorem~\ref{real}. Apply Lemma~\ref{odd} in the free complexification. A circular family of size $d$ generates the algebra of $2d$ free semicirculars by taking real and imaginary parts. Finally $(zu_e)^*(zu_f)=u_eu_f$, so the last assertion follows from the real one.
\end{proof}

For $d=1$ the unitary von Neumann algebra conclusion holds already for every $N\ge2$ by \cite{zoo}. For $d\ge2$ the 3 ranks $d,2d-1,2d$ all give the same von Neumann algebra by \cite{openAI}, and the $C^*$-algebras of $d$ free semicirculars and of $d$ free circulars do not depend on $d$ either, by \cite{shl}. The $C^*$-algebras above are taken in the faithful tracial models throughout.

We can also quantify the approximation by free variables. For instance, for the whole diagonal the sum of the squared errors in operator norm tends to zero, even though we are keeping more and more entries.

\begin{cor}\label{approx}
For a universal constant $C$ and $R(E)\le cN^2$ there are free semicircular generators $s_e$ of $C^*(u_E)$ and free circular generators $c_e$ of $C^*(v_E)$, all standard, such that
\[
 \sum_{e\in E}\|\sqrt N\,u_e-s_e\|^2\le C\frac{R(E)}{N^2},\qquad
 \sum_{e\in E}\|\sqrt N\,v_e-c_e\|^2\le C\frac{R(E)}{N^2}.
\]
The generators may be taken in the common free complexification model with $c_e=z s_e$.
\end{cor}
\begin{proof}
By Theorem~\ref{allorders} the quantity $M$ in Proposition~\ref{coupling} is at most a constant times $\theta^2$. Indeed the majorant starts at $m=2$, and after removing $\theta^2$ it is bounded by the convergent series at $\theta=c^{1/4}$, divided by $\sqrt c$. Apply Proposition~\ref{coupling} and square. For the complex assertion use Lemma~\ref{odd}, observing that multiplication by $z$ preserves the operator norm of each difference.
\end{proof}

For the diagonal this estimate is optimal. Indeed by \cite{bcz} the spectrum of $u_{ii}$ is the interval $[-a,a]$ with $a=2/\sqrt{N+2}$, so we have $\|\sqrt N\,u_{ii}-s\|\ge2-a\sqrt N$ for any standard semicircular $s$, and the sum of the squares is at least of order $4/N$. More generally the estimate is optimal, up to the constant, whenever $R(E)$ is of order $|E|$.

\section{Examples and bounds}

Keep the first $a$ rows of $O_N^+$ and project them onto the first $b$ coordinates. This gives a projected Stiefel frame as in \cite{zoo}. In fact, writing the rows as $(X\ Y)$ with $X$ the retained block, we have $1_a-XX^t=YY^t\ge0$. The incidence matrix of the block has one nonzero singular value $\sqrt{ab}$, so $R=a^2b^2$. The same count applies to any $a$ rows and $b$ columns.

\begin{cor}
There exists $\alpha>0$ such that for $2\le ab\le\alpha N$ the real, projective and complex algebras of the $a\times b$ block are all isomorphic to $F$. In particular for $2\le d\le\alpha N$ this holds for the projected free balls obtained by retaining the first $d$ coordinates of a row of length $N$.
\end{cor}
\begin{proof}
Take $\alpha=\sqrt c$ in Theorems~\ref{real} and \ref{complex}. The projected traces are by definition the restrictions of the row traces \cite{reduction,magic,zoo}.
\end{proof}

The projected ball uses the trace from the larger sphere. For the radial measure on the real ball, the radius is central and diffuse \cite{reduction,zoo}, so the 2 completions have different centers. The case $a=1,b=N$ lies outside the present estimate, even though the full sphere is known to give $F$ for large $N$ by \cite{spheres}.

\begin{cor}
For $N\ge10^{18}$ the $N$ diagonal entries of $O_N^+$ generate $L(F_N)$, the corresponding entries of $U_N^+$ generate $L(F_{2N})$, and the projective entries generate $L(F_{2N-1})$. The same holds for any permutation of the columns.
\end{cor}
\begin{proof}
Here $AA^t=1_N$ and $R=N$, so Theorems~\ref{real} and \ref{complex} apply. The last assertion is clear, the joint law of the entries of $u$ being invariant under permutations of the rows and columns. More generally if each row and column has at most $D$ marks, $\|A\|\le D$ by the row and column sum estimate. Hence $R\le D^2 d\le D^3N$. Any fixed number of permutation matrices can therefore be superposed for large $N$, with the ranks computed using the actual size of the union.
\end{proof}

A denser example comes from choosing the positions at random. The repetitions in our convention are useful here. They measure the concentration of positions in individual rows and columns.

\begin{prop}\label{dense}
There are absolute constants $\beta>0$ and $N_0$ such that for every $N\ge N_0$ there is a set $E$ with
\[
 |E|\ge\beta N^{3/2},\qquad R(E)\le cN^2 .
\]
Conversely every set satisfying the second inequality has $|E|\le c^{1/4}N^{3/2}$.
\end{prop}
\begin{proof}
Choose the entries independently with probability $p=a/\sqrt N$, where $0<a<1$. Then $\mathbb E d=aN^{3/2}$, $Var(d)\le\mathbb E d$, and
\[
 \mathbb E R=N^2p+2N^2(N-1)p^2+N^2(N-1)^2p^4.
\]
The terms count rectangles with 1, 2 or 4 different positions. Choose $a$ with $2a^2+a^4<c/4$. For sufficiently large $N$ we have $\mathbb E R<cN^2/2$, so the rectangle bound holds with probability greater than $1/2$. By Chebyshev's inequality $d\ge a N^{3/2}/2$ with probability tending to one. The 2 events therefore intersect.

Conversely, testing $A$ on the constant unit vector on both sides gives $d/N\le\|A\|$. Since $\|A\|^4\le R$, this gives the upper bound.
\end{proof}

There is an important difference between the 2 full matrices. For $O_N^+$, $N\ge3$, the whole algebra is excluded by strong $1$-boundedness \cite{bv,jung}. For $U_N^+$ the full matrix has free entropy dimension $2$ \cite{spheres}. There is an intermediate problem which concerns both the size of the set of positions and the way in which the free group factor is obtained. Let us first record an easy upper bound.

\begin{prop}\label{allbutone}
Let $N\ge3$ and let $E$ consist of all the positions but one. Then $W^*(u_E)$ is the whole algebra $L^\infty(O_N^+)$, and so is not isomorphic to $F$.
\end{prop}
\begin{proof}
We can assume that the missing position is $(N,N)$. For $k<N$ the orthogonality of the rows $k,N$ shows that $u_{NN}u_{kN}=-\sum_{j<N}u_{Nj}u_{kj}$ belongs to $W^*(u_E)$. The law of $u_{kN}$ has no atoms \cite{bcz}, so $u_{kN}$ has trivial kernel, and multiplying by bounded functions of $u_{kN}$ which approximate its inverse we obtain $u_{NN}\in W^*(u_E)$.
\end{proof}

Thus the largest sets giving the free group factor have between the order of $N^{3/2}$ and $N^2-2$ positions.

\begin{question}
For $N\ge3$ how large can $|E|$ be if $W^*(u_E)$, or the even algebra $W^*(u_eu_f\mid e,f\in E)$, is isomorphic to $F$? In particular, can $E$ contain a fixed positive fraction of all the positions as $N\to\infty$?
\end{question}

Natural test cases are the complement of the diagonal and the first $k$ rows. For $k=N-1$ the orthogonality relations show that the algebra contains all the products $u_{Ni}u_{Nj}$.

For the positions on one row we can say more, by using the results of \cite{spheres}. Write $x_i=u_{1i}$, so that $x=(x_1,\ldots,x_N)$ is the coordinate row of the free real sphere.

\begin{prop}\label{rows}
Let $N\ge3$ and let $E$ consist of $k\ge3$ positions on one row. Then $W^*(u_E)$ embeds into $F$, and its generators have free entropy dimension $\delta_0(u_E)\ge k-1$. In particular this algebra is not strongly $1$-bounded.
\end{prop}
\begin{proof}
By invariance under permutations we can assume $u_E=(x_1,\ldots,x_k)$. By \cite{spheres} the algebra of the whole row embeds into $F$, and $\delta_0(x)=N-1$. Since $\delta_0$ is subadditive, and at most one on a single self-adjoint element \cite{vthree}, we obtain $N-1\le\delta_0(x_1,\ldots,x_k)+N-k$. Strong $1$-boundedness would give $\delta_0\le1$ on every finite family of self-adjoint generators, by \cite{jung}.
\end{proof}

The next section gives $L(F_k)$ whenever sufficiently many entries are omitted. Let us look first at the other end of the range. For $k=N-1$ there is a natural larger algebra, which can be computed.

\begin{prop}\label{reflection}
Let $N\ge64$ and let $\gamma$ be the automorphism of $M=W^*(x_1,\ldots,x_N)$ which changes the sign of $x_N$. Its fixed point algebra is generated by the elements $x_i$ and $x_Nx_ix_N$ with $i<N$ and by $x_N^2$, and we have
\[
 M^\gamma\simeq L(F_{2N-3}).
\]
The algebra $W^*(x_1,\ldots,x_{N-1})$ is a proper subalgebra of $M^\gamma$, the elements $x_Nx_ix_N$ being orthogonal to it.
\end{prop}
\begin{proof}
By \cite{spheres} there is a family $y$ in $W^*(x_1,\ldots,x_{N-1})$ having the law of the coordinate row of the free sphere with $N-1$ coordinates, such that $B=W^*(y)$ and $x_N$ generate $M$. The conjugate variable of $x_N$ relative to $B$ is computed there, and the function used for the transport of $x_N$ is odd in its variable, with coefficients in $B$. Since $\gamma$ fixes $B$, the transport theorem of \cite{spheres}, in its equivariant form, gives a standard semicircular $\xi$, free from $B$, with $W^*(B,\xi)=M$ and $\gamma(\xi)=-\xi$.

Let $e$ be the sign of $\xi$. The fixed point algebra is the closure of the span of the words in $B,\xi$ having an even number of letters $\xi$, so it is generated by $B$, $eBe$ and $|\xi|$. We claim that these $3$ algebras are free. Indeed, in a reduced centered word write the letters from $eBe$ as $ebe$. Between $2$ consecutive letters from $B$ we find $e$, or $c$, or $ce$, or $ec$, or $ece=c$, with $c$ a centered function of $|\xi|$, and similarly at the ends of the word. All these elements of $W^*(\xi)$ are centered, since $e$ and $|\xi|$ are independent, and the trace vanishes by freeness of $\xi$ and $B$. Now $|\xi|$ generates a copy of $L(\mathbb Z)$, and $B*L(\mathbb Z)\simeq L(F_{N-1})$ by \cite{spheres}. Thus, using $L(F_{N-1})=L(\mathbb Z)*L(F_{N-2})$ in the second step, we have
\[
 M^\gamma\simeq B*L(F_{N-1})\simeq (B*L(\mathbb Z))*L(F_{N-2})\simeq L(F_{2N-3}).
\]

For the generation assertion, write $x_N=f|x_N|$ with $f$ the sign of $x_N$. An even word in the coordinates is a product of letters $x_i$ with $i<N$ and of blocks $x_Nwx_N$, with $w$ a word in these letters, and such a block is the product of the elements $fx_if$ between $2$ copies of $|x_N|$. Since $|x_N|$ has trivial kernel \cite{bcz}, multiplying $x_Nx_ix_N$ on both sides by bounded functions of $x_N^2$ which approximate the inverse of $|x_N|$ gives $fx_if$.

For the last assertion we use the free product $\mathbb Z_2^{*N}$ with its canonical generators $g_i$. The diagonal matrix with entries $g_i$ is orthogonal, so $x_i\to x_i\otimes g_i$ extends to a trace preserving embedding of $M$ into $M\otimes L(\mathbb Z_2^{*N})$. The image of $W^*(x_1,\ldots,x_{N-1})$ is contained in the tensor product of $M$ with the algebra of the subgroup generated by $g_1,\ldots,g_{N-1}$. The image of $x_Nx_ix_N$ has second component $g_Ng_ig_N$, which is not in this subgroup. This proves the orthogonality, and $x_Nx_ix_N\ne0$ since $x_N$ has trivial kernel.
\end{proof}

By the results of \cite{spheres} the algebra $W^*(x_1,\ldots,x_{N-1})$ is generated by $y$ and $x_N^2$, and the question is whether $x_N^2$ can be replaced there by a variable which is free from $y$. The classical analogy, where the first $N-1$ coordinates are the product of a point of the smaller sphere and of an independent radius, suggests a positive answer.

\begin{question}\label{rowquestion}
For every fixed integer $n\ge1$, do the first $N-n$ entries on a row of $O_N^+$ generate $L(F_{N-n})$ for all sufficiently large $N$? In particular, what happens at $n=1$?
\end{question}

We end with a computation concerning the first $k$ coordinates, which is formal, in the sense that we do not discuss the existence of the inverses involved. Let $n=N-k$ and put $R=\sum_{j>k}x_j^2$ and $\Phi(h)=\sum_{j>k}x_jhx_j$. Consider the map $\Theta(h)=Rh+hR+2\Phi(h)$ and the tensor $\Theta'=R\otimes1+1\otimes R+2\sum_{j>k}x_j\otimes x_j$, with the conventions that $u\otimes v$ acts by $h\to uhv$ and has trace $Tr(u\otimes v)=\tau(u)\tau(v)$. Given $i\le k$ and a polynomial $P$ in $x_1,\ldots,x_k$, put $h=\Theta^{-1}(x_iP+Px_i)$. The vector with $P$ at position $i$ and $-(x_jh+hx_j)$ at the positions $j>k$ is then tangent to the sphere, and the integration by parts formula of \cite{spheres} leads to
\[
 (\tau\otimes\tau)(\partial_iP)=(2n-2)\tau(h)-2\,Tr(\Theta'^{-1}V_h),
\]
where $V_h=\sum_{j>k}(x_j\otimes hx_j+x_jh\otimes x_j)+1\otimes\Phi(h)+\Phi(h)\otimes1$. To check the divergence, let $A_v$ be the sum of left and right multiplication by $v$. With $h$ held fixed, the derivative of $\Theta(h)$ in the variable $x_j$ is $D_j=A_{A_{x_j}h}+A_{x_j}A_h$. Multiplying out gives
\[
 \sum_{j>k}D_j A_{x_j}=A_h\Theta'+2V_h .
\]
The derivative of $h$ in the $j$-th tail variable is formally $-\Theta'^{-1}D_j$. In the trace of the Jacobian the direct derivatives of the tail components give $-2n\tau(h)$, while those through $h$ give $2\tau(h)+2Tr(\Theta'^{-1}V_h)$ by cyclicity. This gives the displayed formula.

Subject to the inverses and differentiations above being justified, the right hand side is of the form $\tau(\omega(x_iP+Px_i))$, with $\omega\in W^*(x_{k+1},\ldots,x_N)$ not depending on $i,P$. Thus the conjugate variables of $x_1,\ldots,x_k$ are the projections onto the algebra generated by these coordinates of the elements $x_i\omega+\omega x_i$.

For commuting variables we obtain $\omega=(n-2)/(2R)$, in agreement with the classical density of the first $k$ coordinates, which is proportional to $R^{(n-2)/2}$. As a second test take $P=x_i$ and let $N\to\infty$ with $n$ fixed. The last $n$ coordinates multiplied by $\sqrt N$ converge in moments to free semicirculars $s_j$, free from the semicircular limit of $\sqrt N\,x_i$, and with $\Theta,\Theta',V$ constructed from them and with $\rho=\Theta^{-1}(1)$ the formula becomes
\[
 (4n-4)\tau(\rho)-4\,Tr(\Theta'^{-1}V_\rho)=1 .
\]
The program conjugate.py tests this identity numerically for $n=100,400,2500$. It expands the first inverse around $2n(I+\Pi)$, with $\Pi(h)=\tau(h)1$, and the tensor inverse around $2nI$, through order $4$.

The interest in such a formula comes from the fact that $R$ has mean $n/N$ and variance $kn/(N^2(N+1))$, by the Weingarten formula for $4$ entries. Thus $\omega/N$ should be close to $1/2$ when $n$ is large, and one can expect this to hold in operator norm. For $k=\alpha N$ with $0<\alpha<1$ fixed, the first $k$ coordinates would then be a small perturbation of a free semicircular family at the level of the conjugate variables. This is not a perturbation in the sense of Theorem~\ref{transport}, the fourth cumulant tensor having there a norm of order $\alpha$. In the next section we will see how to correct this.

For the unitary matrix, \cite{zoo} gives for $|E|\ge1$ and $N\ge2$ the formula
\[
 W^*(v_E)\simeq W^*(u_eu_f\mid e,f\in E)*L(\mathbb Z).
\]
In the full case the first factor is $L^\infty(PO_N^+)$, which is strongly $1$-bounded for $N\ge3$ by finite index permanence \cite{behy,bv}. In the sparse case of Theorem~\ref{real} with $d\ge2$ the first factor is $L(F_{2d-1})$, which is never strongly $1$-bounded \cite{jung}.

\section{Rows and radial corrections}

Keeping half of a row already gives $R(E)=N^2/4$ at even $N$, far outside the range of Theorem~\ref{real}. We will allow the number of omitted positions to stay fixed as $N$ grows, provided this number is large enough. We will use 2 descriptions of the same variable. Write $x_i=u_{1i}$, fix $2\le k<N$, put $n=N-k$, $\alpha=k/N$ and consider
\[
 r=\sum_{j>k}x_j^2-\frac nN=\alpha-\sum_{i\le k}x_i^2 .
\]
Given a real number $t$ we set
\[
 X_i=\sqrt N\left(x_i+\frac t2(rx_i+x_ir)\right),\qquad i=1,\ldots,k .
\]
These are self-adjoint elements of $W^*(x_1,\ldots,x_k)$. At $t=0$ we have the scaled entries, whose fourth cumulant is given by Proposition~\ref{fourth}, and has norm of order $\alpha$.

\begin{lem}\label{radial}
The family $X$ is centered with covariance $\tau(X_1^2)1_k$, its cumulants of odd order vanish, and
\[
 K_4(X)=c\,(\delta_p+\delta_q),\qquad p=(12)(34),\quad q=(14)(23),
\]
where the number $c$ is given, in terms of $Z=\sum_iX_i^2$, by $k(k+1)c=\tau(Z^2)-(1+1/k)\tau(Z)^2$. Thus $K_4(X)=0$ precisely when the variance of $Z$ equals $\tau(Z)^2/k$.
\end{lem}
\begin{proof}
Let $w$ be the fundamental matrix of $O_k^+$. The matrix $w\oplus1_n$ is orthogonal, so $u\to w\oplus1_n$ defines a morphism at the level of the polynomials in the entries. Composing it with the coproduct we obtain a morphism $\Phi$, defined on the polynomials in the $x_i$, with $\Phi(x_i)=\sum_{l\le k}x_l\otimes w_{li}$ for $i\le k$ and $\Phi(x_j)=x_j\otimes1$ for $j>k$. The invariance of the Haar state gives $(\tau\otimes id)\Phi=\tau(.)1$. We have $\Phi(r)=r\otimes1$, and so $\Phi(X_i)=\sum_lX_l\otimes w_{li}$. Thus the tensor formed by the moments of order $s$ of $X$ is fixed by $w^{\otimes s}$, and is therefore a linear combination of the vectors $\delta_\pi$ with $\pi\in NC_2(s)$, by \cite{orthogonal96}.

This gives the assertions on the moments of order one and $2$, and the vanishing of the odd moments, hence of the odd cumulants. By the moment-cumulant formula $K_4(X)$ is a combination of $\delta_p,\delta_q$ as well, with equal coefficients, the cumulants being invariant under cyclic permutations. Looking at the indices $(i,i,j,j)$ and $(i,i,i,i)$ we obtain, with $m=\tau(X_1^2)$, the formulas $\tau(X_i^2X_j^2)=c+m^2$ for $i\ne j$ and $\tau(X_i^4)=2c+2m^2$. Summing over $i,j$ gives $\tau(Z^2)=k(k+1)(c+m^2)$, and we have $\tau(Z)=km$.
\end{proof}

At $t=0$ we have $Z=N(\alpha-r)$. The trace of this variable is $k$ and its variance is $kn/(N+1)$, as we will see below, and we recover $c=-1/(N+1)$. Thus the radial variable does not fluctuate enough, by a factor $n/(N+1)$, and our task is to amplify its fluctuations. For this we need estimates, and we use the following counting principle. We put $w_i=\sqrt N\,x_i$ and write $b(\pi)$ for the number of blocks of $\pi$. All joins in this section are taken in the lattice of all partitions.

\begin{lem}\label{couples}
Let $N\ge4$ and $J\subset\{1,\ldots,N\}$. Let $\sigma$ be a pairing of $\{1,\ldots,2M\}$, whose pairs we call couples, some of the couples formed by neighbors being marked. Consider the sum, over the indices $j_1,\ldots,j_{2M}\in J$ which are equal on each couple, of the traces of the products $w_{j_1}\ldots w_{j_{2M}}$, where for each marked couple $w_jw_j$ is replaced by $w_jw_j-1$. Assume that $b(\pi\vee\sigma)\le L$ for every $\pi\in NC(2M)$ having even blocks, none of which is a marked couple. Then the sum is at most $768^M|J|^L$ in absolute value.
\end{lem}
\begin{proof}
By Proposition~\ref{cumulant}, applied to the first row, the cumulants of order $2s$ of the variables $w_j$ are of the form $\sum_qc_q\delta_q(j)$, with $q\in NC_2(2s)$. For $s=1$ the coefficient is $1$. For $s\ge2$ the proof of Theorem~\ref{allorders} gives $\sum_q|c_q|\le12^s(4/N)^{s-1}$, since $l(p,q)\ge1$. In both cases $N^{s-1}\sum_q|c_q|\le48^s$. The odd cumulants vanish.

Each trace is the sum over $\pi\in NC(2M)$ of the products of the cumulants along the blocks. A couple of neighbors has cumulant $1$, so the partitions having it as a block contribute the trace of the product with this couple removed. By inclusion-exclusion, after the replacements we are left with the partitions none of whose blocks is a marked couple. Insert now the above formula in each block $V$, of size $2s_V$. We obtain a sum over pairings $Q\le\pi$ of products of coefficients, times $\delta_Q(j)$, and the sum of this indicator over our indices is $|J|^{b(Q\vee\sigma)}$. Since $\pi$ is obtained from $Q$ by joining the $s_V$ pairs inside each block,
\[
 b(Q\vee\sigma)\le b(\pi\vee\sigma)+\sum_V(s_V-1)\le L+\sum_V(s_V-1).
\]
Thus the contribution of $\pi$ is at most $48^M|J|^L$ in absolute value, and there are at most $4^{2M}$ partitions. This gives the result, since $16\cdot48=768$.
\end{proof}

We will need an operator norm estimate, since the radial correction must be inverted inside the algebra. The same count gives this estimate by taking moments of arbitrary order. In the following, put $S=\sum_{i\le k}x_i^2=\alpha-r$ and $\Phi(h)=\sum_{i\le k}x_ihx_i$.

\begin{lem}\label{radialbounds}
For $N\ge4$ we have
\[
 \tau(r^2)=\frac{kn}{N^2(N+1)},\qquad
 \|r\|\le768\,\frac{\sqrt{\min(k,n)}}{N},\qquad
 \|\Phi(r)\|_2\le768^2\,\frac{\sqrt{kn}}{N^2}.
\]
The middle norm is the operator norm in the Haar representation.
\end{lem}
\begin{proof}
The fourth moment tensor of the row is a combination of the 2 pairing vectors with equal coefficients. Hence $\tau(x_i^4)=2\tau(x_i^2x_j^2)$ for $i\ne j$. Multiplying the sphere relation by $x_i^2$ and taking the trace gives $\tau(x_i^2x_j^2)=1/(N(N+1))$ for $i\ne j$. We obtain
\[
 \tau(r^2)=\tau(S^2)-\alpha^2=\frac{k(k+1)}{N(N+1)}-\frac{k^2}{N^2}.
\]
For the operator norm, choose $J$ to be the smaller of the 2 sets of positions. Then $Nr$ is, up to sign, $\sum_{j\in J}(w_j^2-1)$. In the moment of order $2p$ mark all $2p$ couples. No component of $\pi\vee\sigma$ can consist of a single couple, since it would be a block of $\pi$. Lemma~\ref{couples} therefore gives
\[
 N^{2p}\tau(r^{2p})\le768^{2p}|J|^p .
\]
Take $2p$-th roots and use faithfulness of the trace.

For the last estimate we use the omitted entries to write
\[
 N^2\Phi(r)=\sum_{i\le k,\ j>k}w_i(w_j^2-1)w_i .
\]
In the trace of its square the outer couples are $(14),(58)$ and the marked couples are $(23),(67)$. Neither outer couple can be a component on its own. For instance, if $(14)$ were a component it would be a block of $\pi$, forcing the block $(23)$ by noncrossing and evenness. Hence $b(\pi\vee\sigma)\le2$.

In the proof of Lemma~\ref{couples}, every contributing pairing $Q$ respects the 2 disjoint index sets. Let $b_1,b_2$ count the components of $Q\vee\sigma$ in the 2 sets. They are both at least one, and $b_1+b_2\le2+\sum_V(s_V-1)$. Thus the index sum is bounded by
\[
 k^{b_1}n^{b_2}\le kn\,N^{\sum_V(s_V-1)} .
\]
The powers of $N$ cancel against the block estimates exactly as before. This gives $N^4\tau(\Phi(r)^2)\le768^4kn$, as required.
\end{proof}

We can now choose the parameter. At first order $Z$ is an affine function of $r$ with slope $-N(1-t\alpha)$. For $k$ close to $N$ we have to amplify the fluctuations by a factor of order $\sqrt{N/n}$. This explains the size of the interval below.

\begin{prop}\label{root}
Suppose $N\ge10^{84}$ and $10^{-9}N\le k<N$. Then $K_4(X)=0$ for some $t$ with
\[
 -2\sqrt{N/n}<t<0.
\]
Throughout this interval $|t|\cdot\|r\|\le1536/\sqrt N<1$.
\end{prop}
\begin{proof}
The norm bound follows from Lemma~\ref{radialbounds}. Put $T=2\sqrt{N/n}$. Expanding the squares gives
\[
 \frac ZN=\alpha-(1-t\alpha)r+E,\qquad
 E=t(\Phi(r)-r^2)+\frac{t^2}4(r\Phi(r)+\Phi(r)r+rSr+\Phi(r^2)).
\]
Since $\Phi$ is positive with $\Phi(1)=S\le1$, we have $\|\Phi(h)\|\le\|h\|$. Each of the 4 quadratic terms inside the parentheses has operator norm at most $\|r\|^2$. For $|t|\le T$ this gives
\[
 \|E\|_2\le768^2\,T\,\frac{\sqrt{kn}+n}{N^2}+768^2\,T^2\,\frac n{N^2}
 \le\frac{8\cdot768^2}{N}.
\]
Write $m(t)=\tau(Z/N)$ and $v(t)=\|Z/N-m(t)\|_2$. By Lemma~\ref{radial} we have to solve $\sqrt k\,v(t)=m(t)$. At $t=0$ we have $\sqrt k\,v(0)=\alpha\sqrt{n/(N+1)}<m(0)$. At $t=-T$ we have
\[
 \begin{split}
 \sqrt k\,v(-T)-m(-T)
 &\ge\alpha\left((\sqrt{1-\alpha}+2\alpha)\sqrt{\frac N{N+1}}-1\right)
       -(\sqrt k+1)\|E\|_2\\
 &\ge\alpha^2-\frac{3}{2N}-\frac{16\cdot768^2}{\sqrt N}>0 .
 \end{split}
\]
Indeed $1+\alpha\le\sqrt{1-\alpha}+2\alpha\le3$ and $\alpha^2\ge10^{-18}$. The intermediate value theorem finishes the proof.
\end{proof}

The price of the correction is a factor $\sqrt{N/n}$ each time we insert $r$. To pay for it we keep the exact number of independent indices among the omitted entries.

\begin{prop}\label{rowcumulants}
Let $N\ge4$, $2\le k<N$ and $|t|\le2\sqrt{N/n}$. With $D=9\cdot4096\cdot48^3$ we have
\[
 \|K_{2m}(X)\|_2\le D^m n^{1-m/2}
\]
for every $m\ge2$.
\end{prop}
\begin{proof}
Write $X_i=w_i+(t/2)(rw_i+w_ir)$ with $Nr=\sum_{j>k}(w_j^2-1)$. By multilinearity the cumulant at $i_1,\ldots,i_{2m}$ is a sum over the $3^{2m}$ choices of a term in each entry, where the entry number $e$ becomes $w_{i_e}$, or $(w_j^2-1)w_{i_e}$, or $w_{i_e}(w_j^2-1)$, with a factor $t/(2N)$ and a sum over $j>k$ in the last $2$ cases. Fix a choice, with $a$ entries of the last $2$ types. We have $2m$ external letters and $a$ couples of internal letters. By the formula for the cumulants with products as entries \cite{ns}, the cumulant is the sum of the products of cumulants along the blocks of $\pi$, over the noncrossing partitions $\pi$ of the letters satisfying $\pi\vee\eta=1$, where $\eta$ is the partition into entries. Since $\eta$ consists of intervals, its ordinary join with $\pi$ is noncrossing, as can be seen by joining neighbors within each interval. As in the proof of Lemma~\ref{couples}, subtracting $1$ removes the partitions having a couple as a block, and the blocks produce pairings $Q\le\pi$ with coefficients.

Since the external indices are at most $k$ and the internal ones are larger, a pairing $Q$ with nonzero contribution joins external letters with external letters. Thus $Q$ induces a pairing $Q'$ of the $2m$ entries, and with $\sigma$ being the pairing given by the couples, the sum over the internal indices gives $\delta_{Q'}(i)\,n^{b(Q''\vee\sigma)}$, where $Q''$ is the internal part of $Q$. The tensor $\delta_{Q'}$ has norm $k^{m/2}$.

We claim that, with the above notation $s_V$,
\[
 a-b(Q''\vee\sigma)+\sum_V(s_V-1)\ge m-1 .
\]
Indeed $\eta\vee Q'$ has $m$ blocks. Each couple lies in one entry, so joining with a block of $Q''\vee\sigma$ consisting of $l$ couples meets at most $l$ existing blocks, decreasing their number by at most $l-1$. Thus $b(\eta\vee Q)\ge m-a+b(Q''\vee\sigma)$. Joining then the $s_V$ pairs of $Q$ inside each block $V$ of $\pi$ we must arrive at $\pi\vee\eta$, which has one block, and each $V$ decreases the number of blocks by at most $s_V-1$.

Put $s=\sum_V(s_V-1)$ and $b=b(Q''\vee\sigma)$, with $b=0$ if $a=0$. The inequality just proved reads $a+s\ge m-1+b$. We also have $a+2s\ge m$. Indeed if $a>0$ then $b\ge1$, and otherwise $s\ge m-1$ and $m\ge2$.

By $|t|/(2N)\le1/\sqrt{Nn}$, the norm of the term for $Q$ is at most the product of the rescaled coefficients $N^{s_V-1}|c_{Q|V}|$ times
\[
 k^{m/2}(Nn)^{-a/2}n^bN^{-s}
 \le N^{(m-a-2s)/2}n^{b-a/2}
 \le n^{m/2-a-s+b}\le n^{1-m/2}.
\]
The middle inequality uses the sign of the exponent of $N$. By the block estimate in Lemma~\ref{couples}, the sum of the rescaled products over $Q$ is at most $48^{m+a}\le48^{3m}$. There are at most $4^{6m}$ noncrossing partitions and $3^{2m}$ choices of terms. This proves the bound.
\end{proof}

At the root chosen in Proposition~\ref{root}, the first cumulant beyond the covariance which can be nonzero is the sixth. The estimate just proved gives
\[
 \|K_6(X)\|_2\le\frac{D^3}{\sqrt n}.
\]
Thus we can keep $N-n$ entries as $N$ increases, with the same bound throughout. There is still a question of generation. Orthogonality gives $r=\alpha-\sum_{i=1}^k x_i^2$, so we can recover $X$ from the retained entries. To go in the opposite direction we compare 2 copies of these entries giving the same $X$. It is here that the negative sign of $t$ is useful.

\begin{thm}\label{rows2}
For $2\le k\le N-10^{84}$ we have
\[
 \begin{split}
 W^*(u_{11},\ldots,u_{1k})&\simeq L(F_k),\\
 W^*(u_{1i}u_{1j}\mid i,j\le k)&\simeq L(F_{2k-1}),\\
 W^*(v_{11},\ldots,v_{1k})&\simeq L(F_{2k}).
 \end{split}
\]
Moreover, for $k\ge10^{-9}N$ the first algebra is generated by the corrected family $X$ of Proposition~\ref{root}, which satisfies the assumptions of Theorem~\ref{transport} after normalization.
\end{thm}
\begin{proof}
If $k<10^{-9}N$ we have $R(E)=k^2<10^{-18}N^2$, so Theorems~\ref{real} and \ref{complex} apply. Otherwise take $t$ as in Proposition~\ref{root}. By Proposition~\ref{fourth} we have $\tau(rw_1^2)=-n/(N(N+1))$, so
\[
 \tau(X_1^2)\ge1+2t\,\tau(rw_1^2)\ge1 .
\]
Thus $\lambda=\tau(X_1^2)^{-1/2}$ is at most one. By Lemma~\ref{radial} the family $\lambda X$ is centered with covariance $1_k$, its odd cumulants and its fourth cumulant vanish, and by Proposition~\ref{rowcumulants}
\[
 \sum_{m\ge3}(2m)^2\,64^{2m}\|K_{2m}(\lambda X)\|_2
 \le n\sum_{m\ge3}4m^2 y^m\le144ny^3,\qquad y=\frac{64^2D}{\sqrt n}.
\]
Indeed $y<1/2$ and $\sum_{j\ge0}(j+3)^2/2^j=36$. At $n\ge10^{84}$ we have $144ny^3\le0.671$ by direct substitution, see also constants.py. Theorem~\ref{transport} gives an isomorphism of $W^*(X)$ with $L(F_k)$, equivariant for simultaneous sign change.

We must prove that $W^*(X)$ contains the variables $x_i$ with $i\le k$. Consider the free product of $2$ copies of $W^*(x_1,\ldots,x_k)$ with amalgamation over $W^*(X)$, see \cite{popa}, and denote by $a_i,a_i'$ the copies of $x_i$. Put $d_i=a_i-a_i'$. Denote by $\bar a_i$ the half sum of $a_i,a_i'$ and by $\bar r$ the half sum of the $2$ copies of $r=\alpha-\sum_la_l^2$. The difference of the copies of $r$ is $-\sum_l(\bar a_ld_l+d_l\bar a_l)$, and since both copies of $X_i$ coincide we obtain
\[
 d_i+\frac t2\Big(\bar rd_i+d_i\bar r-\sum_l\big((\bar a_ld_l+d_l\bar a_l)\bar a_i+\bar a_i(\bar a_ld_l+d_l\bar a_l)\big)\Big)=0 .
\]
Multiply by $d_i$, sum over $i$ and take the trace. With $G=\sum_l(\bar a_ld_l+d_l\bar a_l)$ this gives
\[
 \sum_i\tau(d_i^2)+t\,\tau\Big(\bar r\sum_id_i^2\Big)-\frac t2\,\tau(G^2)=0 .
\]
Since $t<0$ the last term is positive or zero. Also $\|\bar r\|\le\|r\|$, so the left hand side is at least $(1-|t|\cdot\|r\|)\sum_i\tau(d_i^2)$. The coefficient is strictly positive by Proposition~\ref{root}. Thus $a_i=a_i'$. An element which belongs to both copies has the same conditional expectation onto the second copy and onto $W^*(X)$, so $x_i\in W^*(X)$.

The sign change of the row takes $X$ to $-X$, so the second assertion follows as in the proof of Theorem~\ref{real}. The proof of Lemma~\ref{odd} works for von Neumann algebras as well, by bounded strong-star approximation by polynomials followed by taking odd parts. As in the proof of Theorem~\ref{complex}, in the free complexification we obtain $W^*(v_{11},\ldots,v_{1k})=W^*(zs_1,\ldots,zs_k)$ for a free standard semicircular family $s$ which is free from $z$, and this is the algebra of a circular family.
\end{proof}

By symmetry the same holds for any $k$ positions on a row, and also on a column, by applying the antipode. The large bound on $n$ comes from summing the estimates for the higher cumulants. The cancellation itself already occurs at small dimensions. The program radial.py computes $c$ exactly, as a polynomial of degree $4$ in $t$. Its coefficients confirm the first order behavior
\[
 (k+1)c\simeq\Big(1-\frac kN\Big)\Big(1-\frac{tk}N\Big)^2-1,
\]
and at $N=48$, $k=24$ we find the root $t=-0.8604$ to 4 decimals, the approximation giving $t=2-2\sqrt2=-0.8284$ to the same precision.

How large is the sixth cumulant after the correction? The $5$ noncrossing pairings of $6$ letters form 2 cyclic orbits, represented by $(12)(34)(56)$ and $(14)(23)(56)$, of sizes $2$ and $3$. As in Lemma~\ref{radial}, let $a,b$ be the respective coefficients of the cumulant tensor of the normalized family. They are real here by the Weingarten formula. For $k\ge3$ we can read them off from 2 moments of $Y=\lambda X$,
\[
 a=\tau(Y_1^2Y_2^2Y_3^2)-1,\qquad
 b=\tau(Y_1Y_2^2Y_1Y_3^2)-1 .
\]
Indeed each word admits just one compatible pairing, and the terms involving the fourth cumulant vanish. Any 2 different pairings in the same orbit give one loop, whereas pairings from different orbits give 2. Taking all scalar products into account gives
\[
 \|K_6(\lambda X)\|_2^2=(2k^3+2k)a^2+(3k^3+6k)b^2+12k^2ab.
\]
At a numerical zero of the fourth cumulant the program sixth.py gives the following values for $k=N/2$.
\begin{center}
\begin{tabular}{|r|r|r|r|}
\hline
$N$&$k$&$t$&$\|K_6(\lambda X)\|_2$\\
\hline
$16$&$8$&$-0.92564$&$0.143323$\\
\hline
$32$&$16$&$-0.87657$&$0.106949$\\
\hline
$64$&$32$&$-0.85237$&$0.077638$\\
\hline
\end{tabular}
\end{center}
These values suggest a size of about $0.6/\sqrt N$. Even at this scale the sixth term alone in Theorem~\ref{transport} would require $N$ of order $10^{24}$.

For $k=N-n$ the estimate of Proposition~\ref{rowcumulants} becomes small with $n$. For small fixed $n$ it gives no improvement as $N$ grows. Thus Question~\ref{rowquestion} remains particularly interesting when only a few coordinates are omitted. Another direction is to keep more than one row.

\begin{question}
Is there a similar correction for the blocks with $a$ rows and $b$ columns, with $a\ge2$, where the radial variable becomes a matrix of size $a$?
\end{question}

The first case to look at is $a=2$. For the first $b$ columns the radial matrix is
\[
 \begin{pmatrix}
 \sum_{j\le b}u_{1j}^2 & \sum_{j\le b}u_{1j}u_{2j}\\
 \sum_{j\le b}u_{2j}u_{1j} & \sum_{j\le b}u_{2j}^2
 \end{pmatrix}.
\]
The 2 diagonal entries are self-adjoint and the off-diagonal entries are adjoints of each other. By orthogonality the complementary columns give the identity minus this matrix.

\hypersetup{linkcolor=black,citecolor=black,urlcolor=black}

\end{document}